\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{xurl}
\usepackage[utf8]{inputenc}       
\usepackage{listings}
\lstdefinelanguage{lean}{
  morekeywords={theorem,lemma,def,import,open,namespace,end,by,have,exact,intro,fun,let,in},
  sensitive=true, morecomment=[l]{--}, morecomment=[s]{/-}{-/}}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{184675}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{pdftitle={A formal proof of the Corradi--Katai conjecture under the generalized Riemann hypothesis},
  pdfauthor={Yongkang Li, Yuchang Liu, Zhengwang Luo, Xidan Song}}
\usepackage[capitalize,nameinlink]{cleveref}
\usepackage{enumitem}
\usepackage{needspace}
\newif\iftypicalappendix
\typicalappendixtrue

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{appendix}{Appendix}{Appendices}

\newcommand{\lam}{\lambda}
\providecommand{\R}{\mathbb{R}}
\providecommand{\Z}{\mathbb{Z}}
\providecommand{\N}{\mathbb{N}}

\providecommand{\T}{\mathbb{T}}
\providecommand{\PP}{\mathbb{P}}
\providecommand{\ind}{\mathbf{1}}
\providecommand{\eps}{\varepsilon}
\providecommand{\cL}{\mathcal{L}}
\providecommand{\cP}{\mathcal{P}}
\providecommand{\cA}{\mathcal{A}}

\providecommand{\cX}{\mathcal{X}}
\providecommand{\fM}{\mathfrak{M}}
\providecommand{\fm}{\mathfrak{m}}
\providecommand{\sv}{\mathsf{v}}

\providecommand{\sA}{\mathsf{A}}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Exc}{\mathcal{E}}

\title[Formalizing the Corr\'adi--K\'atai conjecture]{A formal proof of the
Corr\'adi--K\'atai conjecture under the generalized Riemann hypothesis}

\author{Yongkang Li}
\address{Paul G. Allen School of Computer Science and Engineering, University of Washington,
Seattle, WA 98195, USA}
\email{yongkang@cs.washington.edu}

\author{Yuchang Liu}
\address{Department of Mathematics, College of Sciences, Northeastern University,
Shenyang, Liaoning 110819, P.R. China}
\email{liuyuchang0923@gmail.com}

\author{Zhengwang Luo}
\address{Sichuan University, P.R. China}
\email{luozhengwang@stu.scu.edu.cn}

\author{Xidan Song}
\address{\textup{Corresponding author: Xidan Song.} School of Computer Science, Wuhan University}
\email{\href{mailto:liuqingdamafen@whu.edu.cn}{liuqingdamafen@whu.edu.cn}}

\urladdr{\href{https://orcid.org/0000-0003-2612-6296}{0000-0003-2612-6296}}

\thanks{The results reported here were obtained collectively with the Contributors from the
Goldbach Open Conjecture Platform, the Zhihu AI4S Community; selected module contributions are
listed in the appendix.}

\subjclass[2020]{Primary 11N37; Secondary 11P32, 11N36, 11M26, 68V20}
\keywords{Corr\'adi--K\'atai conjecture, Chowla conjecture, Liouville function, M\"obius
function, Brun's sieve, circle method, generalized Riemann hypothesis, formal verification, Lean}
\date{December 11, 2026}

\begin{document}
\raggedbottom

\begin{abstract}
For the Liouville function $\lambda$, the binary Corr\'adi--K\'atai conjecture asserts that the reflected
correlation $S_\lambda(N)=\sum_{1\le n<N}\lambda(n)\lambda(N-n)$ is $o(N)$ as $N$ ranges over
the positive integers. We describe a collaborative Lean~4 proof under the generalized Riemann
hypothesis for Dirichlet $L$-functions. For every $\varepsilon>0$, a theorem in the upstream
development gives $|S_f(N)|\ll_\varepsilon N/(\log N)^{1-\varepsilon}$ for all $N\ge3$ and
both $f=\lambda$ and $f=\mu$, the M\"obius function. The standalone archive exports the
all-integer $o(N)$ theorems and the quantitative bounds for even targets.
The proof combines cancellation on typical pairs with a sieve bound for exceptional pairs.
We explain how doubling transfers the exceptional count to odd targets and identify where
the formal proofs use the imported Dirichlet GRH theorem.

\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Mathematical background}\label{sec:background}

The Liouville function is the completely multiplicative function $\lam(n)=(-1)^{\Omega(n)}$,
where $\Omega(n)$ counts prime factors of the positive integer $n$ with multiplicity. Its values
are expected to behave like independent random signs. For additive patterns this expectation
is expressed by Chowla's conjecture, whose simplest case asserts that
$\sum_{n\le x}\lam(n)\lam(n+h)=o(x)$ for every fixed $h\ge1$.

In 1969 Corr\'adi and K\'atai \cite{CK1969} proposed the analogous statement in which the
shift is replaced by a reflection. With
\begin{equation}\label{eq:G2}
  G_2(N)=\sum_{0<n<N}\lam(n)\,\lam(N-n),
\end{equation}
they conjectured that $G_2(N)=o(N)$ as $N\to\infty$. This is to Chowla's conjecture what the
binary Goldbach problem is to the twin prime problem: the two arguments $n$ and $N-n$ are
coupled through a single large target $N$, and the statement concerns every large $N$ rather
than an average.

De Koninck, Germ\'an and K\'atai \cite{DGK2015} obtained estimates for targets
coprime to an exceptional modulus, in a range depending on the associated Siegel zero. Mangerel \cite{Mangerel2024} proved that
$|G_2(N)|<N-1$ for every $N\ge2$ outside $\{2,3,5,10\}$: both products of signs occur.
Krishnamoorthy \cite{Krishnamoorthy2026} obtained quantitative cancellation for almost all
targets. Two related developments concern different additive patterns. L\"u, Wang and Wu
\cite{LWW2026} studied the M\"obius function at shifted primes, and Lichtman
\cite{Lichtman2026} obtained a near-logarithmic saving for the two-point M\"obius correlation
at shift one. The reflected problem requires estimates uniform in the target $N$.

One reason for the uniformity issue is that, when $q\mid N$ and $(n,q)=1$, a real
Dirichlet character modulo $q$ satisfies
$\chi(n)\chi(N-n)=\chi(-1)$. If $\lambda$ agrees with $\chi$ on many such $n$ and $N-n$,
their contributions have the same sign. This observation explains the role of character
estimates for large divisors of $N$ in the argument below. A quantitative version of this
obstruction is discussed in \cite[Theorem~D]{VV2026}.

\subsection{Results formalized in this project}\label{sec:results}

For $f=\lambda$ or $\mu$, write $S_f(N)=\sum_{0<n<N}f(n)f(N-n)$. All theorem
names below belong to the Lean namespace \texttt{Conjectures.Goldbach}. The collaboration
maintains a standalone release \cite{Repo} and a larger upstream development.
\begin{itemize}
  \item \texttt{KcTargetThm15TwoLiouvilleAllN} and \texttt{KcTargetThm15TwoMoebiusAllN}
  assert that for every $\delta>0$ there is $N_0$ such that $|S_f(N)|\le\delta N$ for all
  $N\ge N_0$. Both are exported by the standalone release.
  \item \texttt{BinaryChowlaLiouville} and \texttt{BinaryChowlaMoebius}, also in the release,
  give $|S_f(H)|\le C_\varepsilon H/(\log H)^{1-\varepsilon}$ for sufficiently large even $H$,
  for every $0<\varepsilon<1$.
  \item The upstream theorem \texttt{KcOmegaTargetMobiusPair} gives a single $C_\varepsilon$
  for both functions and every integer $N\ge3$, for each $\varepsilon>0$
  \cite{UpstreamPair}. Its precise antecedent is displayed in \cref{app:lean}.
\end{itemize}
The analytic input used by these proofs is Dirichlet GRH. The development obtains it from
a vendored Lean theorem, \texttt{New.grh} \cite{GRHLean}. The two \texttt{AllN}
declarations and the even-target theorems have no zero-free premise in their types.
The upstream joint theorem has such a premise, which its proof leaves unused.
Our mathematical statements exhibit the GRH dependence explicitly.

\subsection{Related work}\label{sec:related}
\begin{itemize}
  \item Lin's preprints \cite{Lin2026a,Lin2026b} state, under Dirichlet GRH,
  $S_\mu(N)=o(N)$ and subsequently the near-logarithmic bound for all $N\ge3$.
  Karalis and Cleveland give conditional all-target results for both functions under
  a fixed zero-free half-plane \cite[Theorem~1.5]{KC1}, with a quantitative refinement
  in \cite[Theorem~1.7]{KC3}. Pouly \cite{Pouly2026} gives a reduction and a candidate
  approach to the remaining estimate. Karalis and Cleveland \cite[Section~1.1]{KC1}
  also attribute an earlier Liouville estimate to Guo \cite{Guo2026}, using the
  zero-free region announced in \cite{OpenAIQRH}. We cite Guo's result
  through their account. The second Lin preprint includes Lean material for parts
  of the argument, with analytic estimates supplied as inputs \cite[Section~1.7]{KC1}.
  \item The third author's manuscript \cite{VV2026}, first released under the name
  Visio-Vanitas in December 2026, develops the reflected determinant method for even
  targets by adapting Lichtman's fixed-shift argument. The dated public manuscript
  appeared on 4 December, after the first Karalis--Cleveland deposit and before
  their quantitative preprint of 5 December \cite{KC1,VV2026,KC3}.
  It treats even targets of
  bounded radical and gives a conditional treatment for general even targets.
  \item Alp\"oge announced a Lean proof of GRH for Dirichlet $L$-functions in November
  2026 \cite{Alpoge2026}. Sutherland records the checks of the original development and
  of the shorter upstream rewriting \cite{SutherlandGRH,SutherlandShortGRH}. For the
  shorter rewriting, the readable and compact editions at commit \texttt{72fead10}
  were built and checked against the target statements with multiple kernels, using
  Lean~4.35.0. The correlation project imports a migrated copy of the readable
  development. The upstream GRH checks and the downstream correlation audit have
  different targets and revisions (\cref{sec:pitfalls}).
  Li and Shen also cite the zero theorem in their work on the $1+2$ Goldbach
  problem \cite{LiShen2026}.

  \item Our statements are phrased with Mathlib's definitions of Dirichlet $L$-functions and
  of the Riemann hypothesis, which were contributed by Loeffler and Stoll
  \cite{LoefflerStoll2025}. Their account discusses the translation of analytic statements into Lean.
  \item A shorter description of the artifact, with a chronology of the contributions,
  accompanies its archived version \cite{Repo}.
\end{itemize}

\Needspace{12\baselineskip}
\section{Stating the conjecture in Lean}\label{sec:statement}

The statement of the conjecture needs nothing beyond Mathlib's arithmetic functions and finite
sums. The declaration \texttt{KcTargetThm15TwoLiouvilleAllN} reads:
\par\noindent\begin{minipage}{\linewidth}
\begin{lstlisting}
∀ δ : ℝ, 0 < δ → ∃ N₀ : ℕ, ∀ N : ℕ, N₀ ≤ N →
  |∑ n ∈ Finset.range N,
      (ArithmeticFunction.liouville n : ℝ) * (ArithmeticFunction.liouville (N - n) : ℝ)|
    ≤ δ * (N : ℝ)
\end{lstlisting}
\end{minipage}\par
Three features of this statement deserve comment, because each of them is a place where a
formal statement can silently differ from the intended one.

First, the sum runs over \texttt{Finset.range N}, that is over $0\le n<N$, whereas
\eqref{eq:G2} starts at $n=1$. Arithmetic functions in Mathlib are functions on the natural
numbers that vanish at $0$, so the term $n=0$ contributes nothing. Second, \texttt{N - n} is
subtraction of natural numbers, which Lean truncates at zero. Since $n<N$ throughout the
range, no truncation occurs. Third, the values of \texttt{liouville} are integers, and the
statement casts them to real numbers before multiplying, which is harmless. With these
remarks, the displayed proposition says exactly that for every $\delta>0$ one has
$|G_2(N)|\le\delta N$ for all sufficiently large $N$.

The statement that was posed on the platform, and proved first, carries an additional
antecedent concerning the open critical strip: there is $\beta_0<1$ such that every zero
in this strip of every Dirichlet $L$-function has real part at most $\beta_0$. The proof does not use this assumption
(\cref{sec:pitfalls}), and the artifact contains both versions.

GRH enters the development in the following form. For a real number $\Theta$, the development
defines a proposition \texttt{q7f}~$\Theta$: for every primitive Dirichlet character $\chi$ and
every $z$ with $0<\operatorname{Re}z<1$ and $L(z,\chi)=0$, one has $\operatorname{Re}z\le\Theta$.
The proof of the central estimate begins by deriving \texttt{q7f (1/2)} from \texttt{New.grh},
and then passes it as an explicit argument to the lemmas that need it. In particular the formal Type~I and major-arc lemmas can take this zero-location bound as a
hypothesis. The parity-free typical-sum lemmas instantiate it from the imported theorem.

The quantitative statement \texttt{KcOmegaTargetMobiusPair}, displayed in \cref{app:lean}, is
phrased in the same way; its bound uses the real power function, and the restriction $N\ge3$
guarantees that $\log N>1$.

The file containing \texttt{KcTargetThm15TwoLiouvilleAllN} has about 1600 lines. Its first part assembles an all-target typical-pair
estimate (\cref{sec:typ,sec:odd}).

\section{From sieve bounds to cancellation}\label{sec:route}

\subsection{Bands and the three-way decomposition}\label{sec:bands}

Fix $\varepsilon\in(0,1)$ and a target $H\ge4$, and write $L=\log H$. The proof distinguishes
integers according to their prime factors in a sequence of bands. Put
\begin{equation}\label{eq:bands}
  s(H)=L^{\varepsilon/8},\qquad
  B(H)=\Bigl\lfloor\Bigl(\frac12-\frac{\varepsilon}{4}\Bigr)\frac{\log L}{\log 2}\Bigr\rfloor,\qquad
  I_j(H)=\bigl(\exp(2^{j}s(H)),\ \exp(2^{j+1}s(H))\bigr]\quad(j\ge0).
\end{equation}
An index $j<B(H)$ is a \emph{hit} for a positive integer $n$ if some prime $p\in I_j(H)$ with
$p\nmid H$ divides $n$; we write $J_H(n)$ for the set of hits. For an integer $k\ge1$ we call
$n$ \emph{$k$-typical} with respect to $H$ if $|J_H(n)|\ge3k$. The union of the bands is $(\exp(s(H)),\exp(2^{B(H)}s(H))]$, where
$\tfrac12 L^{1/2-\varepsilon/8}<2^{B(H)}s(H)\le L^{1/2-\varepsilon/8}$.
Each band has reciprocal prime mass $\log 2+o(1)$ as $H\to\infty$, uniformly in its index. For $p\nmid H$, the two sieved classes $0,H\bmod p$ are distinct.
For $p\mid H$ they coincide, which is why the band definition excludes these primes.

The interval $0<n<H$ is the disjoint union of three sets: the $n$ with $H-n$ typical; those
with $n$ typical and $H-n$ not; and the \emph{exceptional set} $\Exc_k(H)$ of those $n$ for
which neither $n$ nor $H-n$ is typical. Since $f(n)f(H-n)$ is invariant under $n\mapsto H-n$,
the sum over the second set equals the sum over the $n$ with $H-n$ typical and $n$ not typical.
Hence $|S_f(H)|$ is at most the sum of three terms: the absolute values of two sums over $n$
with $H-n$ typical, one of them with the additional restriction that $n$ is not typical, and
the cardinality of $\Exc_k(H)$ (\cref{lem:threeway}). The first two are small because of
cancellation, the third because the set is sparse.

These definitions are used verbatim in the formal statements, in which the two estimates are
separate theorems that could be, and were, proved by different contributors. The decomposition
is the lemma \texttt{three\_way\_reflected\_bound}.

\subsection{Exceptional pairs}\label{sec:exc}

The Lean theorem for this count is
\texttt{ChowlaReflected\allowbreak ExceptionalPairs}. For
every $\varepsilon\in(0,1)$ and $k\ge1$ there are $C$ and $H_0$ such that
$|\Exc_k(H)|\le CH/L^{1-\varepsilon}$ for all even $H\ge H_0$. It is unconditional. Its proof
is a classical sieve argument, which we give in full in \cref{app:proofs} and summarize here.

If $n\in\Exc_k(H)$, then $n$ and $H-n$ together have hits in at most $6k-2$ bands, so there is
a set $S$ of at least $B(H)-6k+2$ bands in which no prime $p\nmid H$ divides $n(H-n)$. For a prime
$p\nmid H$, the condition $p\mid n(H-n)$ singles out the two distinct residue classes $0$ and
$H$ modulo $p$. Brun's pure sieve therefore bounds the number of such $n$ by
$H\prod_p(1-2/p)$ plus the explicit errors in \cref{lem:brun}, where the product is over the primes of the bands
in $S$ that do not divide $H$. By Mertens' theorem the product is $\ll L^{-(1-\varepsilon/2)}$.
The primes dividing $H$ that were removed from the bands do not matter, because $H$ has at
most $L^{1-\varepsilon/8}$ prime factors exceeding $\exp(L^{\varepsilon/8})$. Finally the
number of possible sets $S$ is at most $(\log L)^{6k}$, which is less than $L^{\varepsilon/2}$.

This term is the bottleneck of the whole argument: it is responsible for the exponent
$1-\varepsilon$ in the final bounds, exactly as for fixed shifts \cite{Lichtman2026}.
The formal proof imports only Mathlib and has about 2400 lines.

\subsection{Typical pairs}\label{sec:typ}

The Lean theorem
\texttt{ChowlaTypical\allowbreak Liouville\allowbreak Cancellation} gives the following cancellation
estimate, with a counterpart for $\mu$. For every $\varepsilon\in(0,1)$ and $A>0$ there are $k$, $C$
and $H_0$ such that both sums over $n$ with $H-n$ $k$-typical described in \cref{sec:bands} are
at most $CH/L^{A}$ in absolute value, for all even $H\ge H_0$. This is by far the largest part
of the development, about 20\,000 lines for $\lam$. Appendix~\ref{app:typical} explains the determinant method and the hypotheses of the formal
estimates. The parity-free sums used here are the Lean lemmas specified in
\cref{prop:typical}.

The indicator of typical integers is written as a sum over disjoint patterns, each prescribing
$k$ active bands. For each pattern, a variant of Vaughan's identity due to Lichtman
\cite{Lichtman2026} splits the sum into Type~I and Type~II sums. In a Type~II sum the
summation variable factors as $mn$, and Ramar\'e's identity extracts from $H-mn$ a product $a$
of primes from the active bands. After an application of the Cauchy--Schwarz inequality one
has to count, with oscillating weights, the solutions of the determinant equation
\begin{equation}\label{eq:det}
  bmn-ars=H(b-a),
\end{equation}
which replaces the equation $bmn-ars=a-b$ of the fixed-shift problem. The condition
\eqref{eq:det} is detected by a Fourier integral that keeps the divisibility $H\mid bmn-ars$
explicit, and the range of integration is divided into major and minor arcs.

On the minor arcs, the solutions of \eqref{eq:det} are organized according to the $H$ lattices
$\{(x,y)\in\mathbb{Z}^2:y\equiv\alpha x \pmod H\}$. In a suitable basis of such a lattice, of
determinant $-H$, the factor $H$ cancels from the relative determinant. The box and the support
conditions still depend on $H$. The resulting analysis uses the moment method of
\cite{LWW2026,Lichtman2026}. The formal minor-arc lemma has no zero-free premise
and imposes coprimality conditions on both coefficient sequences.

On the major arcs, the divisibility by $H$ leads to mean values over Dirichlet characters
whose modulus is a multiple of a large divisor of $H$, hence possibly as large as $H$ itself.
Two estimates for such characters $\chi$ are needed: a power saving in sums of a non-principal
$\chi$ over intervals whose length is a small power of $H$, and cancellation in
$\sum_{k\le U}\mu(k)\chi(k)k^{i\tau}$. For moduli of this size neither is known
unconditionally, and both follow from a zero-free half-plane. This is where the manuscript
uses its hypothesis, and it corresponds to the obstruction described in \cref{sec:background}.

In the formal proof the four estimates are the lemmas
\texttt{typeI\_phiJ\_liouville\_bound}, \texttt{major\_arc\_chowla\_bound},
\texttt{minor\_arc\_chowla\_bound} and \texttt{typeII\_total\_bound}. The first two take the
hypothesis \texttt{q7f (1/2)} of \cref{sec:statement} as an argument; the minor-arc bound does
not. In \cite{VV2026} the Type~I sums are estimated using a Bombieri--Vinogradov theorem.
The Lean Type~I proof uses the GRH input.

\section{Odd targets}\label{sec:odd}

The manuscript \cite{VV2026} and the first formal theorems concern even targets, whereas the
conjecture concerns all $N$. The passage to odd targets required two observations. Neither is
deep, but together they are the part of the project that is not contained in \cite{VV2026}.

First, the typical-sum estimate has a parity-free implementation. Both its Liouville
and M\"obius forms quantify over all $H\ge H_0$, with the same band definitions as for
even $H$. This can be checked directly in the declarations cited in \cref{prop:typical}.

The second concerns the exceptional pairs, whose count is available as a theorem about even
$H$ with private auxiliary lemmas. Instead of modifying that proof, the formal development
reduces odd targets to even ones: for every $H\ge4$ and $k\ge1$, the map $n\mapsto2n$ is an
injection of $\Exc_k(H)$ into $\Exc_{2k+2}(2H)$. Indeed, a prime that produces a hit of $2n$
with respect to $2H$ is odd, divides $n$ and does not divide $H$; and since
$\log 2H\le2\log H$, the band of index $j$ for $2H$ is contained in the union of the bands of
index $j$ and $j+1$ for $H$. Thus $2n$ has at most $2|J_H(n)|+2$ hits with respect to $2H$,
which explains the parameter $2k+2$. The details are in \cref{app:odd}. This reduction first
appeared in the module \texttt{KcRadicalChowlaMoebius}, and was then reused for $\lam$ and for
the quantitative statement.

In fact the detour is not necessary: the sieve argument of \cref{sec:exc} uses only that the
sieving primes do not divide $H$, and it proves the bound for all $H$ (\cref{app:proofs}). The
doubling argument has the practical advantage of using the existing theorem as a black box,
which is how independent contributions are most easily combined in a project of this kind.

\section{Reading the formal hypotheses}\label{sec:pitfalls}

The original platform tasks for all $N$ display the assumption that, for some
$\beta_0<1$, the real parts of all Dirichlet $L$-function zeros in the open critical
strip are at most $\beta_0$. A proof can establish an implication $P\to Q$ using
an imported proof of $Q$, independently of $P$. This is what happens here.
For example, the upstream quantitative proof \cite{UpstreamPair} begins with
\par\noindent\begin{minipage}{\linewidth}
\begin{lstlisting}
  intro _ ε hε
\end{lstlisting}
\end{minipage}\par
and invokes typical-sum lemmas that ultimately use \texttt{New.grh}. The unused binder
explains how the zero-free premise in the theorem type and the stronger analytic input in
the proof coexist. A derivation using just the displayed half-plane premise would require
a separate analysis.

The archived \texttt{Audit.lean} asks Lean to display the axioms of ten declarations:
eight correlation results and two imported results, \texttt{New.grh} and
\texttt{riemannHypothesis}. An independent Linux source-build report at commit
\texttt{618956e} records only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} for those declarations, using cached Mathlib dependencies
\cite{LinuxAudit}. The upstream joint quantitative theorem has its own source and
verification history \cite{UpstreamPair}. Sutherland's independent checks of the GRH
input use the upstream Lean~4.35.0 development \cite{SutherlandShortGRH}.

The correspondence with standard mathematics must also be checked at the level of
definitions. Here the endpoint $n=0$, natural-number subtraction and the coercions
are addressed in \cref{sec:statement}. The imported statements use Mathlib's
\texttt{DirichletCharacter.LFunction}, \texttt{riemannZeta} and
\texttt{RiemannHypothesis}. We use Dirichlet GRH as an explicit mathematical
hypothesis throughout, without reconstructing its analytic proof. Loeffler and Stoll
\cite{LoefflerStoll2025} discuss a related issue concerning the value assigned
to $\zeta$ at its pole in formal statements.

\section{Consequences}\label{sec:conseq}

Fix $0<\varepsilon<1$ and one function $f$. In \cref{prop:typical} choose $A=1$ and
take its $k$ in \cref{prop:exceptional}. The three-way decomposition then gives
$|S_f(H)|\le 2CH/L+C'H/L^{1-\varepsilon}$ for all sufficiently large $H$.
Increase the constant to cover the finitely many $3\le H<H_0$ and take the maximum
of the constants for $\lambda$ and $\mu$. If $\varepsilon\ge1$, use
$|S_f(N)|\le N-1$ and $\log N>1$ for $N\ge3$. Thus for every $\varepsilon>0$,
under Dirichlet GRH, one has for all $N\ge3$

\begin{equation}\label{eq:main}
  \Bigl|\sum_{0<n<N}\lam(n)\lam(N-n)\Bigr|\le\frac{C_\varepsilon N}{(\log N)^{1-\varepsilon}}
  \qquad\text{and}\qquad
  \Bigl|\sum_{0<n<N}\mu(n)\mu(N-n)\Bigr|\le\frac{C_\varepsilon N}{(\log N)^{1-\varepsilon}} .
\end{equation}
This is the conclusion of the upstream theorem \cite{UpstreamPair}. Taking
$\varepsilon=1/2$ gives $S_f(N)=O(N/\sqrt{\log N})$ and hence the conjecture.
The archived declaration
\texttt{KcTargetThm15TwoLiouvilleAllN} uses this choice of exponent in its own threshold argument.

A consequence of \eqref{eq:main}, noted in \cite{KC1,Repo}, is that the four sign patterns of
the pair $(\lam(n),\lam(N-n))$ are asymptotically equally frequent: for $s,t\in\{-1,1\}$ the
number of $n$ with $0<n<N$, $\lam(n)=s$ and $\lam(N-n)=t$ is $N/4+o(N)$. To see this, one sums
$\tfrac14(1+s\lam(n))(1+t\lam(N-n))$ over $n$; the linear terms are $o(N)$ by the prime number
theorem in the form $\sum_{n\le x}\lam(n)=o(x)$. This deduction has not been formalized.

The release also contains small-radical theorems for
$\rad(N)=\prod_{p\mid N}p\le (\log N)^A$, with fixed $A\ge1$:
\texttt{KcRadicalChowlaLiouville} and \texttt{KcRadicalChowlaMoebius}.
Their proofs apply the general GRH argument. In contrast, Theorem~A of \cite{VV2026}
treats even targets with a fixed upper bound on the radical by an unconditional
argument. Karalis and Cleveland \cite{KCsr} treat even targets with a radical bounded by
a fixed power of the logarithm.

For two numerical examples, $G_2(326)=-127$ and $G_2(100000)=-525$.
Here $326=2\cdot163$, and the quadratic character of discriminant $-163$
equals $-1=\lambda(p)$ for every prime $p\le37$. These finite values illustrate
the reflected sum defined in \eqref{eq:G2}.

\subsection*{Formalization and reproducibility}
The standalone Lean project uses Lean~4.36.0 and a pinned Mathlib revision
\cite{Lean4,Mathlib,Repo}. Its fourteen correlation modules total 105,652 source
lines, including 38,944 in the two principal typical-sum developments.
The repository and the archived software release v1.0.0
are available at the following addresses.
\begin{center}
\url{https://github.com/Goldbach-Proofs/binary-goldbach-chowla/tree/main}\\[2pt]
\url{https://doi.org/10.5281/zenodo.24971842}
\end{center}
The archive contains the Lean sources, build instructions, audit entry point and
an earlier project preprint. The all-target joint quantitative declaration is available
separately in the upstream source \cite{UpstreamPair}.

\section{Acknowledgements}

The authors gratefully acknowledge the Contributors from the Goldbach Open Conjecture Platform,
the Zhihu AI4S Community (\url{https://www.goldbach.tech/}), who contributed the formal proofs
described here (\cref{app:lean}) and who develop and maintain the collaborative verification
infrastructure on which this work rests. We also thank the authors of Mathlib and of the formal
proof of GRH.

The Lean proofs were developed with large language models operating as coding agents
under human supervision. The manuscript was drafted with AI assistance. OpenAI Codex
assisted with mathematical and bibliographic review, editing and preparation of this version.

\appendix

\section{The decomposition and the exceptional pairs}\label[appendix]{app:proofs}

We use the notation of \cref{sec:bands}, with $L=\log H$. The two inputs to the
decomposition have different origins. The first comes from the all-target
typical-sum lemmas in the Lean development. The second follows from the sieve
argument below for every sufficiently large integer $H$.

\begin{proposition}[Typical pairs]\label[proposition]{prop:typical}
Assume GRH. For every $\varepsilon\in(0,1)$ and $A>0$ there are $k\ge1$, $C>0$ and
$H_0$ such that for every $H\ge H_0$,
\begin{align*}
  \Bigl|\sum_{\substack{0<n<H\\ H-n\ \text{$k$-typical}}}\lam(n)\lam(H-n)\Bigr|&\le\frac{CH}{L^{A}},\\
  \Bigl|\sum_{\substack{0<n<H\\ H-n\ \text{$k$-typical},\ n\ \text{not $k$-typical}}}\lam(n)\lam(H-n)\Bigr|&\le\frac{CH}{L^{A}} .
\end{align*}
The same holds with $\mu$ in place of $\lam$, with its own choice of $k$, $C$ and $H_0$.
\end{proposition}

The two bounds correspond to the two values of a Boolean parameter in
\texttt{ChowlaLiouvilleTop.\allowbreak kcl\_\allowbreak typical\_\allowbreak all\_allN} and
\texttt{ChowlaTop.\allowbreak kc\_typical\_all} in the archived sources \cite{Repo}.
Both lemmas allow every integer $H\ge H_0$ and obtain the character zero bound
they use from \texttt{New.grh}. See \cref{sec:typ,sec:odd} for the analytic
inputs and the passage from the original even-target statements.

\begin{proposition}[Exceptional pairs]\label[proposition]{prop:exceptional}
For every $\varepsilon\in(0,1)$ and $k\ge1$ there are $C>0$ and $H_0$ such that for every
integer $H\ge H_0$,
\[
  |\Exc_k(H)|\le\frac{CH}{L^{1-\varepsilon}} .
\]
\end{proposition}

\begin{lemma}[Three-way decomposition]\label[lemma]{lem:threeway}
Let $f:\mathbb{N}\to[-1,1]$, let $H\ge1$ and let $T\subseteq\mathbb{N}$. Then
\begin{align*}
  \Bigl|\sum_{0<n<H}f(n)f(H-n)\Bigr|
  \le{}& \Bigl|\sum_{\substack{0<n<H\\ H-n\in T}}f(n)f(H-n)\Bigr|
  +\Bigl|\sum_{\substack{0<n<H\\ H-n\in T,\ n\notin T}}f(n)f(H-n)\Bigr|\\
  &+\#\{0<n<H:\ n\notin T,\ H-n\notin T\}.
\end{align*}
\end{lemma}

\begin{proof}
The interval $0<n<H$ is the disjoint union of the three sets defined by the conditions
$H-n\in T$; $H-n\notin T$ and $n\in T$; $n\notin T$ and $H-n\notin T$.
The summand $f(n)f(H-n)$ is invariant under the involution $n\mapsto H-n$ of the interval, which
maps the second set onto $\{n:\ H-n\in T,\ n\notin T\}$. The sum over the third set is bounded
trivially.
\end{proof}

We prove \cref{prop:exceptional} by Brun's pure sieve. No hypothesis on zeros
is used. Throughout, $\varepsilon\in(0,1)$ and $k\ge1$ are fixed, $H$ is large in terms of
$\varepsilon$ and $k$, and $s=s(H)$, $B=B(H)$ and $I_j=I_j(H)$ are as in \cref{sec:bands}.
For a set $S\subseteq\{0,\dots,B-1\}$ of bands we write
\[
  \mathcal{Q}(S)=\{\,p\ \text{prime}:\ p\nmid H\ \text{and}\ p\in I_j\ \text{for some}\ j\in S\,\}.
\]

\begin{lemma}[Mertens]\label[lemma]{lem:mertens}
There is an absolute constant $c_0$ such that
$\bigl|\sum_{p\le y}1/p-\log\log y\bigr|\le c_0$ for all $y\ge3$. Consequently, if
$\exp(s)\ge3$, then for every $j\ge0$
\[
  \Bigl|\sum_{p\in I_j}\frac1p-\log 2\Bigr|\le 2c_0
  \qquad\text{and}\qquad
  \Bigl|\sum_{j=0}^{B-1}\sum_{p\in I_j}\frac1p-B\log 2\Bigr|\le 2c_0 .
\]
\end{lemma}

\begin{proof}
The first assertion is Mertens' second theorem. The interval $I_j$ has the endpoints
$\exp(2^js)$ and $\exp(2^{j+1}s)$, and $\log\log\exp(2^{j+1}s)-\log\log\exp(2^{j}s)=\log2$.
The union of the intervals $I_j$ with $j<B$ is $(\exp(s),\exp(2^{B}s)]$, and
$\log\log\exp(2^{B}s)-\log\log\exp(s)=B\log2$.
\end{proof}

\begin{lemma}[Primes dividing the target]\label[lemma]{lem:excised}
For every $H\ge4$,
\[
  \sum_{\substack{p\mid H\\ p>\exp(s)}}\frac1p\le L^{1-\varepsilon/8}\exp\bigl(-L^{\varepsilon/8}\bigr).
\]
\end{lemma}

\begin{proof}
Each prime $p\mid H$ with $p>\exp(s)$ contributes more than $s=L^{\varepsilon/8}$ to
$\log H=L$. Hence there are at most $L^{1-\varepsilon/8}$ such primes, and each of them has
reciprocal less than $\exp(-L^{\varepsilon/8})$.
\end{proof}

\begin{lemma}[Brun's pure sieve for reflected pairs]\label[lemma]{lem:brun}
Let $H\ge1$, let $\mathcal{Q}$ be a finite set of primes not dividing $H$, put
$X=2\sum_{p\in\mathcal{Q}}1/p$, and let $m\ge0$ be an integer. Then
\[
  \#\{\,0<n<H:\ p\nmid n(H-n)\ \text{for all}\ p\in\mathcal{Q}\,\}
  \le H\prod_{p\in\mathcal{Q}}\Bigl(1-\frac2p\Bigr)+H\,\frac{X^{2m+1}}{(2m+1)!}
  +\bigl(2|\mathcal{Q}|+1\bigr)^{2m}.
\]
\end{lemma}

\begin{proof}
For $p\in\mathcal{Q}$ the condition $p\mid n(H-n)$ means that $n\equiv0$ or $n\equiv H\pmod p$,
and these two residue classes are distinct because $p\nmid H$. Hence, for a squarefree integer
$d$ composed of primes of $\mathcal{Q}$, the integers $n$ with $p\mid n(H-n)$ for all $p\mid d$
form $2^{\omega(d)}$ residue classes modulo $d$, and their number $A_d$ in the interval $0<n<H$
satisfies $|A_d-2^{\omega(d)}H/d|\le2^{\omega(d)}$. By the Bonferroni inequality at the even
level $2m$, the left-hand side of the lemma is at most
\[
  \sum_{\substack{d\mid\prod_{p\in\mathcal{Q}}p\\ \omega(d)\le2m}}\mu(d)A_d
  \le H\sum_{r=0}^{2m}(-1)^re_r+\sum_{r=0}^{2m}\binom{|\mathcal{Q}|}{r}2^r,
\]
where $e_r$ denotes the $r$-th elementary symmetric polynomial in the numbers $x_p=2/p$,
$p\in\mathcal{Q}$. The last sum is at most
$\sum_{r=0}^{2m}(2|\mathcal{Q}|)^r\le(2|\mathcal{Q}|+1)^{2m}$.
Since $0<x_p\le1$, the Bonferroni inequalities for independent events of probabilities $x_p$
give
\[
  \sum_{r=0}^{2m+1}(-1)^re_r\le\prod_{p\in\mathcal{Q}}(1-x_p)\le\sum_{r=0}^{2m}(-1)^re_r ,
\]
so that $\sum_{r=0}^{2m}(-1)^re_r\le\prod_{p\in\mathcal{Q}}(1-x_p)+e_{2m+1}$. Finally
$e_{2m+1}\le X^{2m+1}/(2m+1)!$, because $X=\sum_{p\in\mathcal{Q}}x_p$.
\end{proof}

\begin{proof}[Proof of \cref{prop:exceptional}]
Let $n\in\Exc_k(H)$ and put $T=J_H(n)\cup J_H(H-n)$, so that $|T|\le6k-2$. For each such subset $T$ write $S(T)=\{0,\dots,B-1\}\setminus T$. For the
particular $T$ associated with $n$, no prime of $\mathcal{Q}(S(T))$ divides $n(H-n)$. Hence
\begin{equation}\label{eq:exc-union}
  |\Exc_k(H)|\le\sum_{\substack{T\subseteq\{0,\dots,B-1\}\\ |T|\le6k-2}}
  \#\{\,0<n<H:\ p\nmid n(H-n)\ \text{for all}\ p\in\mathcal{Q}(S(T))\,\}.
\end{equation}
Fix $T$ in this sum and put $S=S(T)$. By the definition of $B$ we have
$(\tfrac12-\tfrac\varepsilon4)\log L-\log2\le B\log2\le(\tfrac12-\tfrac\varepsilon4)\log L$,
so \cref{lem:mertens,lem:excised} give
\[
  \Bigl(\frac12-\frac\varepsilon4\Bigr)\log L-c_1\le\sum_{p\in\mathcal{Q}(S)}\frac1p
  \le\Bigl(\frac12-\frac\varepsilon4\Bigr)\log L+2c_0
\]
with a constant $c_1$ depending only on $k$. Indeed, removing the at most
$6k-2$ bands in $T$ costs at most $(6k-2)(\log 2+2c_0)$ in reciprocal prime
mass, and removing prime divisors of $H$ costs at most $1$ for sufficiently large
$H$ by \cref{lem:excised}. Therefore
\[
  \prod_{p\in\mathcal{Q}(S)}\Bigl(1-\frac2p\Bigr)\le\exp\Bigl(-2\sum_{p\in\mathcal{Q}(S)}\frac1p\Bigr)
  \le e^{2c_1}L^{-(1-\varepsilon/2)},
\]
and $X=2\sum_{p\in\mathcal{Q}(S)}1/p\le2\log L$ once $H$ is large. We apply \cref{lem:brun}
with $m=\lceil10\log L\rceil$. Since $(2m+1)!\ge((2m+1)/e)^{2m+1}$ and $2m+1\ge20\log L$,
\[
  \frac{X^{2m+1}}{(2m+1)!}\le\Bigl(\frac{eX}{2m+1}\Bigr)^{2m+1}
  \le\Bigl(\frac e{10}\Bigr)^{20\log L}\le L^{-2}.
\]
Every prime of $\mathcal{Q}(S)$ is at most $\exp(2^Bs)\le\exp(L^{1/2-\varepsilon/8})$, because
$2^B\le L^{1/2-\varepsilon/4}$. In particular $|\mathcal{Q}(S)|\le\exp(L^{1/2-\varepsilon/8})$ and
\[
  \bigl(2|\mathcal{Q}(S)|+1\bigr)^{2m}\le\exp\bigl(2m\,(L^{1/2-\varepsilon/8}+2)\bigr)\le\frac{H}{L^{2}}
\]
for large $H$, since $H=e^{L}$. Thus each term of \eqref{eq:exc-union} is at most
$(e^{2c_1}+2)H/L^{1-\varepsilon/2}$. The number of sets $T$ is at most
$(B+1)^{6k-2}\le(\log L)^{6k}\le L^{\varepsilon/2}$ for large $H$, and the proposition follows.
\end{proof}

The sieve applies at either parity because $p\nmid H$ makes $0$ and $H$
distinct modulo $p$. The formally stated even-target estimate can also be
transferred to odd targets by \cref{lem:doubling}.

\iftypicalappendix
\section{Typical pairs: analytic reductions}\label[appendix]{app:typical}

We describe the reflected Type~I/II reduction from Luo's manuscript \cite{VV2026}, based on
the fixed-shift method of Lichtman \cite{Lichtman2026}. We track the local intervals, the
common-prime error and the divisibility condition on the major arcs for either parity of $H$.
The estimates for typical pairs used in the main text are the formal GRH-based estimates
described in \cref{sec:typ}. We distinguish those inputs from the
analytic reductions under the following zero-free hypothesis.

\begin{hypothesis}\label[hypothesis]{T:hyp:qrh}
There is $\theta_0\in(0,\tfrac12]$ such that $L(s,\chi)\ne0$ for every primitive Dirichlet
character $\chi$ and every $s$ with $\operatorname{Re}s>1-\theta_0$.
\end{hypothesis}

The choice $\theta_0=1/2$ is the Dirichlet GRH (the pole at $1$ for the trivial primitive
character is understood).

\begin{remark}[Scope of the reduction]\label[remark]{T:prop:typ-qrh}
For the M\"obius sums in \cref{prop:typical}, the analysis below proves the Type~I bound
unconditionally and the major-arc bound under \cref{T:hyp:qrh}. Completing this route under
that hypothesis requires the minor-arc bound for the same coefficient sequences and boxes.
Their precise supports matter in this last step; see \cref{T:sec:minor-closure}.
\end{remark}

\emph{Notation.} In this appendix we write $\cL$ for $\log H$, which is $L$ in the body of
the paper, and $\alpha=\varepsilon/8$. The sets $\cP_j^{(H)}$, $1\le j\le B$, defined below
consist of the primes $p\nmid H$ in the bands $I_{j-1}(H)$ of \eqref{eq:bands}, so that
typical integers are those of \cref{sec:bands}. The exceptional pairs are treated in
\cref{app:proofs}. The letters $m,n,r,s$, $A$, $B$, $C$, $X$, $Y$ are used as in
\cite{Lichtman2026}; in particular $A$ and $B$ denote several different quantities, as there.

\subsection{Parameters and prime intervals} \label{T:sec:setup}

Let $H$ be a large integer and put $\cL := \log H$. We fix $0 < \eps < 1$ and choose the parameters of~\cite[(3.1)]{Lichtman2026} as follows:
\begin{equation} \label{T:eq:params}
  \alpha = \frac{\eps}{8}, \qquad
  \beta = \frac{1}{2} - \frac{\eps}{8}, \qquad
  \jmath = \frac{\eps}{32}, \qquad
  \varrho = \frac{1}{2}, \qquad
  \zeta = \frac{1 + \beta}{2}, \qquad
  \gamma = \beta - \alpha = \frac{1}{2} - \frac{\eps}{4},
\end{equation}
Thus $2\gamma=1-\eps/2$, $\beta+\jmath<\varrho<1-\beta-\jmath$, and
$z=\exp(\cL^\zeta)$ exceeds every scale $Y\le\exp(O_k(\cL^\beta))$ below by a factor tending to infinity.

\subsubsection{Boundary truncation and prime intervals}
For a desired saving $\cL^{-A}$ fix $K>A+5$ and put $D_0=H\cL^{-K}$.
The two boundary segments of length $D_0$ contribute $O(D_0+1)$ to the original
bounded correlation. Divide $[D_0,H/2]$ into intervals with a common endpoint ratio
$r=(H/(2D_0))^{1/J_0}$, where $J_0=\lceil\log(H/(2D_0))/\log 2\rceil$.
For large $H$, $\sqrt 2\le r\le2$. Use these intervals on the lower half and their reflections on the
upper half, allocating shared endpoints once. A lower interval has endpoints $x,rx$;
an upper interval has endpoints $H-ry,H-y$. Each is denoted by $I=(u_1,u_2]$ and satisfies
\begin{equation}\label{T:eq:dyadic-range}
 D_0\le u_1<u_2\le H-D_0,\qquad |I|\ge D_0/4,\qquad
 u_2\le2u_1,\qquad \log u_1=\cL+O_K(\log\cL).
\end{equation}
There are $O_K(\log\cL)$ intervals.

Exclude the prime divisors of $H$ from the ambient bands. Put
\[
  B := \left\lfloor \frac{\gamma \log \cL}{\log 2} \right\rfloor,
  \qquad
  \lambda_j := 2^{j-1}\cL^\alpha \quad (1 \le j \le B),
\]
and define the $H$-coprime prime intervals
\begin{equation} \label{T:eq:H-coprime-intervals}
  \cP_j^{(H)} := \bigl\{ p \in \PP : e^{\lambda_j} < p \le e^{2\lambda_j},\; p \nmid H \bigr\},
  \qquad
  V_j^{(H)} := \sum_{p \in \cP_j^{(H)}} \frac{1}{p}.
\end{equation}
Since $H$ has at most $\cL / \lambda_j \le \cL^{1-\alpha}$ distinct prime divisors exceeding $e^{\lambda_j}$, the excluded reciprocal mass satisfies
\begin{equation} \label{T:eq:H-excluded-mass}
  0 \le \sum_{\substack{e^{\lambda_j} < p \le e^{2\lambda_j} \\ p \mid H}} \frac{1}{p}
  \le \cL^{1-\alpha} e^{-\cL^\alpha} \ll_A \cL^{-A}
\end{equation}
uniformly for all $H$ and $1 \le j \le B$. Therefore $V_j^{(H)} = \log 2 + o(1)$ uniformly in $H$, and every product $a \in \cA^{(H)} := \{p_1 \cdots p_k : p_i \in \cP_{j_i}^{(H)}\}$ satisfies $\gcd(a, H) = 1$. We write $\cP_0^{(H)}=\bigcup_{j=1}^B\cP_j^{(H)}$.
\subsection{Patterns, Type~I sums and the smooth cutoff} \label{T:sec:typeI}

Define $\omega_j^{(H)}(n)=\#\{p\in\cP_j^{(H)}:p\mid n\}$ and
$u_j^{(H)}(n)=\ind_{\omega_j^{(H)}(n)>0}$. Typicality means that at least $3k$ bands
are occupied. Partition the typical integers by their first $3k$ occupied indices
$j_0<\cdots<j_{3k-1}$. This gives at most $B^{3k}$ disjoint patterns
$\phi_J=\phi_J^+\phi_J^-$, as in \cite[Section~4]{Lichtman2026}.
The $k$ active indices in $\phi_J^+$ are $j_0,j_3,\ldots,j_{3k-3}$,
with consecutive $\lambda$-parameters in ratio at least $8$; the passive factor
$\phi_J^-$ is invariant under multiplication by active primes.
Write $s_n$ for the part of $n$ supported on primes at most $z$, with multiplicities.
The two sums require respectively the weights $\mathcal U(s_n)=1$ and
$\mathcal U(s_n)=\ind_{n\ {\rm exceptional}}$; the latter depends only on $s_n$ since all band primes are below $z$.
It suffices to obtain the following estimate for each interval in \eqref{T:eq:dyadic-range},
each pattern and each fixed bounded weight $|\mathcal U|\le1$ on the smooth part, increasing the
precision in the individual estimates to absorb the pattern and interval counts:

\begin{equation} \label{T:eq:pattern-goal}
  \sum_{n \in I} \mu(n)\,\mathcal{U}(s_n)\,\mu(H - n)\,\phi_J(H - n) \ll_A H \cL^{-A}.
\end{equation}

Applying the smooth--rough Vaughan identity~\cite[Proposition~5.2]{Lichtman2026} with $x=u_1$ and cutoff $W=x^{1/100}$ decomposes the left-hand side of \eqref{T:eq:pattern-goal} into $-S_{\rm I} + S_{\rm II} + O_A(H\cL^{-A})$, where
\begin{align*}
  S_{\rm I} &= \sum_{q \le W^5} A_q \sum_{qh \in I} R_z(h)\,\mu(H - qh)\,\phi_J(H - qh), \\
  S_{\rm II} &= \sum_{\substack{m, n > W^2 \\ mn \in I}} \mu(m)R_z(m)\mathcal{B}(n)\,\mu(H - mn)\,\phi_J(H - mn),
\end{align*}
with $|A_q| \le \tau(q)$, $A_q = 0$ for $q > x^{1/20}$, $|\mathcal{B}(n)| \le \tau(n)$, and $R_z(m) = \ind_{P^-(m) > z}$.

\begin{proposition}[Unconditional Type~I cancellation for $H - qh$] \label[proposition]{T:prop:typeI}
For all large $H$, uniformly over the intervals $I$ of \eqref{T:eq:dyadic-range} and all patterns $\phi_J$, one has unconditionally
\[
  S_{\rm I} \ll_A H \cL^{-A}.
\]
\end{proposition}
\begin{proof}
Expand $R_z(h)$ by finite inclusion--exclusion with $R_1 = \lceil C_0 \log \cL \rceil$ (divisors $r \le z^{R_1+1} = H^{o(1)}$) and $\phi_J$ by Brun's finite expansion (squarefree divisors $d \le D_{R_1} = H^{o(1)}$ supported on $\cP_0^{(H)}$). The truncation errors are $O_A(H\cL^{-A})$ as in the proof of~\cite[Proposition~5.5]{Lichtman2026}.

For the main term, put $h = r\ell$ and $v := H - qr\ell \in H - I \subseteq [1, H]$. If $d \mid v = H - qr\ell$, then any prime $p \mid \gcd(d, qr)$ divides $H$; since $d$ is supported on $\cP_0^{(H)}$ we have $\gcd(d, H) = 1$, forcing $\gcd(d, qr) = 1$ automatically. By the Chinese remainder theorem, $v \equiv H \pmod{qr}$ and $v \equiv 0 \pmod d$ combine into a single residue class $v \equiv a_{q,r,d} \pmod{qrd}$. Grouping by $m = qrd \le x^{1/20} z^{R_1} D_{R_1} = H^{1/20 + o(1)} \ll H^{1/2}(\log H)^{-B(A)}$, the weighted Bombieri--Vinogradov theorem for $\mu$ \cite[Lemma~5.4]{Lichtman2026}, which goes back to \cite{MurVat18} (it is needed here uniformly over \emph{all} residue classes $a \pmod m$, coprime or not) gives
\[
  \sum_{m \le H^{1/20+o(1)}} \tau_4(m)\,E_\mu(H; m) \ll_A H \cL^{-A}. \qedhere
\]
\end{proof}

\subsubsection{Positivity-preserving $(1+\kappa)$-boxes, smooth cutoff, and Type~II reduction}

By \cite[Lemma~5.3]{Lichtman2026}, discarding the terms with
$|\mathcal B(n)|>\cL^C$, $C=A+15$, costs $O(H\cL^{4-C})$. Partition the
remaining pairs into boxes $(M,(1+\kappa)M]\times(N_0,(1+\kappa)N_0]$ intersecting
$mn\in I$, starting the component partitions at $W^2$. In a lower interval take
$\kappa=1/4$. Then all products in an intersecting box are at most
$(1+\kappa)^2H/2<H$. In an upper interval take $\kappa=y/(8H)$; then
$\kappa\gg\cL^{-K}$ and all products in a box are at most
$(1+3\kappa)(H-y)\le H-5y/8$. The number of boxes is at most
$O_K(\cL^{2K+2})$, by counting each coordinate's scales separately. Every box has
$H\cL^{-K}/2\le X=MN_0\le H$ and $M,N_0\ge H^\delta$ for $\delta=1/100$
and sufficiently large $H$. In particular, $H-mn>0$ on the entire product support.

\begin{lemma}[Smooth Mellin separation with logarithmic frequency cap] \label[lemma]{T:lem:smooth-mellin}
For $I$ as in \eqref{T:eq:dyadic-range}, put $\Delta=|I|\cL^{-2A-16}$.
There exists a smooth cutoff $W_I$ supported on $[u_1,u_2]$, equal to one on
$[u_1+\Delta,u_2-\Delta]$, such that substitution of $W_I(mn)$ for
$\ind_{mn\in I}$ costs $O_A(H\cL^{-A-1})$ in $S_{\rm II}$. If
$T_0=\cL^{2A+K+20}$, then for each fixed $D>0$, uniformly in $w>0$,
\[
 W_I(w)=\frac1{2\pi}\int_{|v|\le T_0}\widetilde W_I(iv)w^{-iv}\,dv
          +O_{A,K,D}(\cL^{-D}),\qquad
 \int_{|v|\le T_0}|\widetilde W_I(iv)|\,dv\ll_{A,K}\log\cL.
\]
\end{lemma}
\begin{proof}
Choose monotone smooth transitions of width $\Delta$, with values in $[0,1]$.
Writing $d_j$ for the $j$-fold divisor function, the absolute weight of the
factorizations of $w=mn$ is at most $d_3(w)$ since $|\mathcal B(n)|\le d_2(n)$.
Cauchy--Schwarz and $\sum_{w\le H}d_3(w)^2\le\sum_{w\le H}d_9(w)\ll H\cL^8$
bound the two transition strips by $O(\sqrt{H(\Delta+1)}\cL^4)$.
The Mellin transform has size $O(\min(1,|v|^{-1}))$ by bounded variation.
Repeated integration by parts bounds it also by
$O_j((u_2/\Delta)^j|v|^{-j})$. Since $u_2/\Delta\le4\cL^{2A+K+16}$,
choosing $j$ in terms of $A,K,D$ gives the stated integrable tail.
The total absolute weight of an individual box is $O(X\cL^C)$, so a fixed
sufficiently large $D$ absorbs the tail after summation.
\end{proof}

Finally, in any $(1+\kappa)$-box $(M, (1+\kappa)M] \times (N_0, (1+\kappa)N_0]$, since $R_z(m) = 1$ implies $P^-(m) > z$ and $H$ has at most $\cL^{1-\zeta}$ prime divisors exceeding $z$, the contribution of $m$ with $\gcd(m, H) > 1$ is bounded by
\begin{equation} \label{T:eq:m-coprime-H}
  \sum_{\substack{p \mid H \\ p > z}} \sum_{\substack{m \sim M \\ p \mid m}} \sum_{n \sim N_0} \cL^C
  \ll \cL^{1-\zeta} \frac{X}{z} \cL^C \ll_A H \cL^{-A-10}.
\end{equation}
Embedding the $(1+\kappa)$-box into the ambient dyadic box $(M, 2M] \times (N_0, 2N_0]$, we define
\[
  \alpha_m := \mu(m) R_z(m) \ind_{\gcd(m,H)=1} \ind_{M < m \le (1+\kappa)M}\, m^{-iv},
  \qquad
  \beta_n := \mathcal{B}(n) \ind_{N_0 < n \le (1+\kappa)N_0}\, n^{-iv}
\]
Here $|\beta_n|\le\cL^C$ and no coprimality with $H$ is imposed on $n$.
The numbers of boxes and dyadic scales and the Mellin $L^1$ norm are each bounded
by a fixed power of $\cL$. Below, the requested logarithmic saving in each
individual box can be increased by any fixed amount; the parameters $K,C$ of
the decomposition are held fixed in this step.

\subsection{Ramar\'e's identity and the major and minor arcs} \label{T:sec:ramare}

Fix a box $M, N_0 \ge H^\delta$, $X = M N_0 \in [\frac{1}{2}H\cL^{-K}, H]$ with $\alpha_m, \beta_n$ supported on $(M, (1+\kappa)M] \times (N_0, (1+\kappa)N_0]$ (so $H - mn > 0$ throughout), and consider the Type~II sum
\[
  T(\alpha, \beta) := \sum_{m \sim M} \sum_{n \sim N_0} \alpha_m \beta_n\,\mu(H - mn)\,\phi(H - mn),
\]
where the $k$ active prime intervals of the pattern have reciprocal masses $V_i$ and $V=\prod_i V_i\asymp_k1$. Write $e(t)=\exp(2\pi i t)$.

For any $p \in \cP_0^{(H)}$ and $m \in \operatorname{supp}(\alpha)$, we have $p \nmid m$ (as $p < z < P^-(m)$), so $p^2 \mid H - mn$ fixes $n \equiv H\overline{m} \pmod{p^2}$. Since $p^2=H^{o(1)}\ll N_0$, summing $O(N_0/p^2+1)$ over $m,p$ gives $O(X \cL^{2C} e^{-\cL^\alpha}) \ll_A X \cL^{-A}$. Applying Ramar\'e's identity~\cite[Lemma~6.1]{Lichtman2026}, inserting the smooth dyadic partition $\sum_{Y \in 2^\Z} \eta_Y(a) = 1$ ($\operatorname{supp}(\eta) \subseteq [1, 4]$), and applying Cauchy--Schwarz in the cofactor $q = (H - mn)/a \le H/Y$ gives
\[
  |T(\alpha,\beta)| \ll_k \sum_Y \left(\frac{H}{Y}\,Q_Y\right)^{1/2} + O_A(H\cL^{-A}),
\]
where $Q_Y := V^{-2} S_Y$ and
\[
  S_Y := \sum_{\substack{a,b \in \cA^{(H)},\; m,n,r,s \\ (H - mn)/a = (H - rs)/b \in \N}} \eta_Y(a)\eta_Y(b)\,\alpha_m\overline{\alpha_r}\beta_n\overline{\beta_s}.
\]

\begin{lemma}[Shared active primes and reflected determinant identity] \label[lemma]{T:lem:shared-H}
\begin{enumerate}[label=(\roman*)]
  \item The total absolute contribution to $S_Y$ of pairs $(a,b)$ with $\gcd(a,b) > 1$ is $O_{A,k}(XY\cL^{-A})$.
  \item For $\gcd(a,b) = 1$ and $a,b \in \cA^{(H)}$, the cofactor equality $(H - mn)/a = (H - rs)/b \in \N$ is equivalent to the determinant equation
  \begin{equation} \label{T:eq:det-H}
    b m n - a r s = H(b - a),
  \end{equation}
  together with $mn < H$ and $rs < H$. Moreover, \eqref{T:eq:det-H} with $\gcd(a,b) = 1$ automatically implies $\gcd(b,s) = \gcd(a,n) = 1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $\ell\in\cA^{(H)}\cap[Y,4Y]$,
$d\mid H-\ell h$ implies $(d,\ell)=1$, so $h$ lies in one class modulo $d$.
The largest-factor bound $\tau(u)^2\le d_4(u)\le4\sum_{d\mid u,\ d\le u^{3/4}}d_3(d)$ gives
\[
 \sum_{X\le H-\ell h\le4X}\tau(H-\ell h)^2
 \ll (X/Y)\cL^3+X^{3/4}\cL^2\ll(X/Y)\cL^3 .
\]
Cauchy--Schwarz in the common cofactor bounds a fixed pair by
$O((X/Y)\cL^{4C+3})$ in the absolute sum. For each $a$ and each $p\mid a$,
there are $O(Y/p)$ multiples $b$ of $p$ in $[Y,4Y]$ (necessarily $p\le4Y$).
Thus $O_k(Y^2e^{-\cL^\alpha})$ pairs share a prime. This proves (i) and gives
an absolute bound $O_k(XY\cL^{4C+3})$ for the original cofactor sum.
(ii) Rearranging $b(H - mn) = a(H - rs)$ gives $bmn - ars = H(b - a)$. Since $\gcd(a,b) = 1$, $a \mid b(H - mn)$ forces $a \mid H - mn$ and $b \mid H - rs$. If a prime $p \mid \gcd(b,s)$, then \eqref{T:eq:det-H} implies $p \mid Ha$; since $p \in \cP_0^{(H)}$ we have $p \nmid H$, forcing $p \mid a$, contradicting $\gcd(a,b) = 1$. By symmetry $\gcd(a,n) = 1$.
\end{proof}

\subsubsection{The fiber-locked major/minor arc split}

Set $t := bmn - ars$. Because $a,b \in [Y, 4Y]$, any solution of \eqref{T:eq:det-H} satisfies both $H \mid t$ and $|t/H| = |b - a| \le 3Y$. Choose an even real function $\psi_1 \in C_c^\infty(\R)$ equal to $1$ on $[-4, 4]$ and supported on $[-C_\psi, C_\psi]$. Fix $A_0 > 0$ and define the major and minor arcs in the \emph{scaled} frequency $\theta \in \T$:
\begin{equation} \label{T:eq:arcs-theta}
  \fM_\theta := \bigcup_{\substack{1 \le q \le \cL^{A_0} \\ (j,q) = 1}} \left\{ \theta \in \T : \left\|\theta - \frac{j}{q}\right\| \le \frac{2\cL^{A_0}}{Y} \right\},
  \qquad
  \fm_\theta := \T \setminus \fM_\theta.
\end{equation}
We define the \emph{fiber-locked} major and minor arc kernels by
\begin{align}
  \widetilde{H}^{\rm maj}(t; a, b) &:= \ind_{H \mid t}\,\psi_1\!\left(\frac{t}{HY}\right) \int_{\fM_\theta} e\!\left(\theta\left(\frac{t}{H} - b + a\right)\right) d\theta, \label{T:eq:Hmaj-opt2} \\
  \widetilde{H}^{\rm min}(t; a, b) &:= \ind_{H \mid t}\,\psi_1\!\left(\frac{t}{HY}\right) \int_{\fm_\theta} e\!\left(\theta\left(\frac{t}{H} - b + a\right)\right) d\theta. \label{T:eq:Hmin-opt2}
\end{align}
On the support of $\eta_Y(a)\eta_Y(b)$, Fourier orthogonality gives the exact partition
\[
  \ind_{t = H(b - a)} = \widetilde{H}^{\rm maj}(t; a, b) + \widetilde{H}^{\rm min}(t; a, b).
\]
Let $\widetilde Q_Y^{\rm min}$ denote the normalized minor-arc sum over
$(a,b)=1$ and $\widetilde Q_Y^{\rm maj}$ the normalized major-arc sum over
all $(a,b)$, with weights as in $V^{-2}S_Y$. Then for every fixed $D>0$,
\[
 Q_Y=\widetilde Q_Y^{\rm maj}+\widetilde Q_Y^{\rm min}+O_{D,k}(XY\cL^{-D}).
\]
Indeed, remove the shared-prime terms from the original cofactor sum by
\cref{T:lem:shared-H} before replacing the equality by a determinant.
Restoring the shared-prime pairs only in the major-arc sum is justified by the next lemma.

\begin{remark}[Why fiber-locking is essential]
The factor $\ind_{H\mid t}$ in both \eqref{T:eq:Hmaj-opt2} and \eqref{T:eq:Hmin-opt2} has two uses:
\begin{enumerate}[label=(\roman*)]
  \item Every transition in $\widetilde{Q}_Y^{\rm min}$ preserves the exact $H$-adic fiber, and on $t = H\widetilde{t}$ the minor-arc kernel $\widetilde{H}^{\rm min}(H\widetilde{t}; a, b)$ coincides with the fixed-shift kernel $H^{\rm min}(\widetilde{t}; b, a)$ of~\cite[Section~6]{Lichtman2026}.
  \item On $\widetilde{Q}_Y^{\rm maj}$, the divisibility indicator $\ind_{H \mid t}$ converts the major arcs into a character-aspect mean square modulo $qH$, which isolates the zero-free input that is needed.
\end{enumerate}
\end{remark}

\begin{lemma}[Exceptional major-arc endpoints and absolute bounds] \label[lemma]{T:lem:maj-abs}
\begin{enumerate}[label=(\roman*)]
\item The absolute contribution to $\widetilde Q_Y^{\rm maj}$ from pairs
 sharing a prime, or from coprime pairs with $(b,s)>1$ or $(a,n)>1$,
 is $O_{A,k}(XY\cL^{-A})$. For coprime pairs the latter conditions cover
 $bmn=ars$, since $(b,r)=1$ by roughness.
 \item The termwise absolute sums for the original cofactor constraint and the
 major arcs are respectively $O_k(XY\cL^{4C+3})$ and $O_k(XY\cL^{4C+3+3A_0})$.

\end{enumerate}
\end{lemma}
\begin{proof}
We have $|\widetilde{H}^{\rm maj}(t;a,b)| \ll \ind_{H \mid t}\,\cL^{3A_0}/Y$. Fix $a, b \in \cA^{(H)} \cap [Y, 4Y]$ and set $k_0 = mn, l_0 = rs \in [X, 4X]$ with $X \le 3H$. Because $\gcd(a, H) = \gcd(b, H) = 1$, the congruence $a l_0 \equiv b k_0 \pmod H$ pins $l_0$ to a unique residue class modulo $H$ once $k_0$ is fixed; since $l_0 \le 12H$, there are at most $12 = O(1)$ choices of $l_0$ per $k_0$ (and symmetrically $O(1)$ choices of $k_0$ per $l_0$). Thus for any $p \mid b$,
\[
  \sum_{\substack{k_0, l_0 \le 4X \\ b k_0 \equiv a l_0 \pmod H,\; p \mid l_0}} \tau(k_0)\tau(l_0)
  \ll \left(\sum_{k_0 \le 4X} \tau(k_0)^2\right)^{1/2} \left(\sum_{u \le 4X/p} \tau(pu)^2\right)^{1/2}
  \ll X p^{-1/2} \cL^3.
\]
Summing over $O(Y^2)$ pairs $(a,b)$ and $k$ choices of $p \mid b$ yields $O_k(XY \cL^{4C+3+3A_0} p_{\min}^{-1/2}) \ll_{A,k} XY\cL^{-A}$. Dropping $p \mid l_0$ gives $\widetilde{Q}_Y^{\rm maj, abs} \ll_k XY\cL^{4C+3+3A_0}$. For the shared-prime contribution use the same unrestricted estimate for a fixed $(a,b)$ and the count $O_k(Y^2e^{-\cL^\alpha})$ from \cref{T:lem:shared-H}. The absolute cofactor bound was proved there as well.
\end{proof}

\subsection{Major arcs}\label{T:sec:major}

In this section we prove the major-arc estimate
\begin{equation} \label{T:eq:maj-goal}
  \bigl|\widetilde{Q}_Y^{\rm maj}\bigr| \ll_A XY \cL^{-A}
\end{equation}
for all $H$ under \cref{T:hyp:qrh}.

\subsubsection{Exact reduction via Parseval modulo $H$ and orthogonal $g = \gcd(n, qH)$ splitting}

Write $\psi_1(u) = \int_\R \widehat{\psi}_1(\xi)\,e(\xi u)\,d\xi$ with $|\widehat{\psi}_1(\xi)| \ll_K (1 + |\xi|)^{-K}$. For the divisibility indicator use
\[
  \ind_{H\mid bmn-ars}=H^{-1}\sum_{u\bmod H} e\bigl(u(bmn-ars)/H\bigr).
\]
Parameterize $\theta \in \fM_\theta$ as $\theta = j/q + \omega/Y$ with $1 \le q \le \cL^{A_0}$, $(j,q) = 1$, and $|\omega| \le 2\cL^{A_0}$. Here and below $j$ runs through reduced residues modulo $q$ once. The arcs are disjoint for large $H$, since distinct reduced fractions have spacing at least $\cL^{-2A_0}$ whereas $Y\ge e^{\cL^\alpha}/4$. Grouping the phases into $(b,m,n)$ and $(a,r,s)$ gives
\[
  \widetilde{Q}_Y^{\rm maj} = V^{-2} \sum_{q \le \cL^{A_0}} \sum_{(j,q)=1} \frac{1}{Y} \int_{|\omega| \le 2\cL^{A_0}} \int_\R \widehat{\psi}_1(\xi) \, \mathcal{S}_H(q, j, \omega, \xi)\, d\xi\, d\omega,
\]
where
\[
  \mathcal{S}_H(q, j, \omega, \xi) := \frac{1}{H} \sum_{u \pmod H} \left| \sum_{b,m,n} \eta_Y(b)\,\alpha_m\beta_n\, e\!\left(\frac{uq+j}{qH} bmn - \frac{jb}{q} + \frac{\omega+\xi}{HY} bmn - \frac{\omega b}{Y}\right) \right|^2.
\]

\begin{lemma}[Parseval mod $H$, Cauchy--Schwarz mod $qH$, and orthogonal $g$-split] \label[lemma]{T:lem:parseval-qH}
Define
\[
  G_{q,j,\omega,\xi}(k) := \sum_{\substack{b \in \cA^{(H)},\; m \sim M,\; n \sim N_0 \\ bmn = k}} \eta_Y(b)\,e\!\left(-\frac{jb}{q} - \frac{\omega b}{Y}\right) \alpha_m \beta_n \, e\!\left(\frac{\omega+\xi}{HY} k\right).
\]
Then for every $1 \le q \le \cL^{A_0}$, $(j,q)=1$, and $\omega, \xi \in \R$:
\begin{equation} \label{T:eq:parseval-chain}
\begin{aligned}
  \mathcal{S}_H(q,j,\omega,\xi)
  &= \sum_{r \pmod H} \left| \sum_{c = 0}^{q - 1} e\!\left(\frac{jc}{q}\right) \sum_{k \equiv r + cH \pmod{qH}} G_{q,j,\omega,\xi}(k) \right|^2 \\
  &\le q \sum_{r' \pmod{qH}} \left| \sum_{k \equiv r' \pmod{qH}} G_{q,j,\omega,\xi}(k) \right|^2.
\end{aligned}
\end{equation}
Moreover, since every $b \in \cA^{(H)}$ and $m \in \operatorname{supp}(\alpha)$ satisfies $\gcd(bm, qH) = 1$, the right-hand side splits orthogonally by $g = \gcd(n, qH)$:
\begin{equation} \label{T:eq:orth-g-split}
\begin{aligned}
  &\sum_{r' \pmod{qH}} \left| \sum_{k \equiv r' \pmod{qH}} G(k) \right|^2 \\
  &\qquad = \sum_{g \mid qH} \sum_{\substack{r'' \pmod{Q_g} \\ (r'', Q_g) = 1}} \left| \sum_{\substack{b, m, n' \\ bmn' \equiv r'' \pmod{Q_g} \\ \gcd(n', Q_g) = 1}} \widetilde{\eta}(b)\,\alpha_m\,\beta_{gn'}\,e\!\left(\frac{\omega+\xi}{HY} b m g n'\right) \right|^2,
\end{aligned}
\end{equation}
where $Q_g := qH / g$ and $\widetilde{\eta}(b) := \eta_Y(b) e(-jb/q - \omega b/Y)$.
\end{lemma}
\begin{proof}
Parseval's identity over $\Z/H\Z$ gives the equality in \eqref{T:eq:parseval-chain}: writing $k = r + \ell H$ with $0 \le r < H$, we have $e(jk/(qH)) = e(jr/(qH))\,e(j\ell/q)$, where $|e(jr/(qH))| = 1$ and $\ell \pmod q$ determines $c \in \{0, \dots, q-1\}$ with $k \equiv r + cH \pmod{qH}$. Applying Cauchy--Schwarz over $0 \le c < q$ gives the inequality in \eqref{T:eq:parseval-chain}. Finally, $p_{\min}(\cP_0^{(H)}) > e^{\cL^\alpha} > \cL^{A_0} \ge q$ and $P^-(m) > z > q$, together with $\gcd(bm, H) = 1$, imply $\gcd(bm, qH) = 1$; hence $\gcd(bmn, qH) = \gcd(n, qH)$, yielding the exact orthogonal partition \eqref{T:eq:orth-g-split}.
\end{proof}

Next, we excise the negligible tail of $n \sim N_0$ with $\gcd(n, qH) > N_0^{1/2}$: setting $\beta_n^{\rm bad} := \beta_n \ind_{\gcd(n, qH) > N_0^{1/2}}$, the number of $n \sim N_0$ in $\operatorname{supp}(\beta^{\rm bad})$ is at most $\sum_{g \mid qH, \, g > N_0^{1/2}} (2N_0/g) \le 2 N_0^{1/2} \tau(qH) \ll_\eta N_0^{1/2} H^\eta$. For each fixed $(b_1, b_2, m_1, n_1)$, the congruence $b_2 m_2 n_2 \equiv b_1 m_1 n_1 \pmod{qH}$ pins $m_2 n_2 \in [X, 4X]$ to $O(1)$ values (as $X \le 3H \le 3qH$), each with $\le \tau(m_2 n_2) \ll_\eta H^\eta$ factorizations. Thus $\beta^{\rm bad}$ contributes at most
\[
  V^{-2} \cdot \frac{\cL^{O(1)}}{Y} \cdot Y^2 \cdot M \cdot N_0^{1/2} H^{2\eta}
  \ll X Y H^{-\delta/2 + 2\eta} \ll_A X Y \cL^{-A}.
\]
Henceforth we may restrict to $g \mid qH$ with $g \le N_0^{1/2}$, so that $N_1 := N_0 / g \ge H^{\delta/2}$ and $Q_g = qH/g \ge H^{\delta/2}$.

For fixed $a,b$ the congruence modulo $H$ pairs each product $mn$ with $O(1)$
products $rs$ and conversely, as in \cref{T:lem:maj-abs}. The unnormalized
congruence energy with bounded unit phases is therefore $O_k(Y^2 X\cL^{2C+3})$,
uniformly in the frequencies. The same bound holds after the orthogonal $g$-split at
modulus $qH$, by character orthogonality and the same product count.
Thus Schwartz decay lets us truncate $|\xi|\le\cL^{A_0+2}$ at a cost
$O_D(XY\cL^{-D})$ for any fixed $D$ in the integrated major-arc sum.
Separate the factor $e((\omega+\xi)bmn/(HY))$ by Mellin inversion of
$\Phi(u)=\eta_0(u)e((\omega+\xi)(X/H)u)$ at $u=bmn/(XY)$, with
$\eta_0$ a fixed smooth function equal to one on $[1,16]$ and supported in
$[1/2,32]$. The derivatives are bounded by fixed powers of $\cL$.
Integration by parts gives an $L^1$ norm bounded by a fixed power of $\cL$
and an $O_D(\cL^{-D})$ tail beyond $T_1=\cL^{A_0+5}$, for each fixed $D$.
Using the preceding energy bound for this tail, character orthogonality and
Cauchy--Schwarz in the Mellin integral reduce \eqref{T:eq:maj-goal} to the
following estimate with arbitrarily large fixed logarithmic saving, uniformly
for $q\le\cL^{A_0}$ and $|t|\le T_1$:
\begin{equation} \label{T:eq:char-energy-goal}
  \sum_{\substack{g \mid qH \\ g \le N_0^{1/2}}} \frac{1}{\varphi(Q_g)} \sum_{\chi \pmod{Q_g}}
  \bigl|A_Y(\chi, t)\bigr|^2\,\bigl|M_\mu(\chi, t)\bigr|^2\,\bigl|N_{\beta,g}(\chi, t)\bigr|^2
  \ll_A V^2 Y^2 X \cL^{-A},
\end{equation}
where
\begin{align*}
  A_Y(\chi, t) &:= \sum_{b \in \cA^{(H)}} \eta_Y(b)\,e\!\left(-\frac{jb}{q} - \frac{\omega b}{Y}\right) b^{it}\chi(b), \\
M_\mu(\chi,t)&:=\sum_{M<m\le(1+\kappa)M}\mu(m)R_z(m)\ind_{(m,H)=1}m^{i(t-v)}\chi(m), \\
  N_{\beta,g}(\chi, t) &:= \sum_{n' \sim N_0/g} \beta_{gn'} (gn')^{it} \chi(n').
\end{align*}

\subsubsection{Character expansion of $e(-jb/q)$, dyadic prime splitting, and Gram duality}

Because every $b \in \cA^{(H)}$ satisfies $\gcd(b, q) = 1$, expand the rational phase $e(-jb/q)$ in Dirichlet characters modulo $q$:
\begin{equation} \label{T:eq:e-jbq-expand}
  e\!\left(-\frac{jb}{q}\right) = \sum_{\psi \pmod q} \Omega_\psi(-j)\,\psi(b),
  \qquad
  \Omega_\psi(-j) := \frac{1}{\varphi(q)} \sideset{}{^*}\sum_{u \pmod q} \overline{\psi(u)}\,e\!\left(-\frac{ju}{q}\right),
\end{equation}
where $|\Omega_\psi(-j)|\le1$. Intersect each active interval with dyadic
intervals $(P_i,2P_i]$, writing $\mathcal P_{j_i,r_i}$ for the resulting intersections. There are $O_k(\cL^{k\beta})$ tuples contributing to
the support of $\eta_Y$, each with $\prod P_i\asymp_kY$ and
$\frac12e^{\cL^\alpha}\le P_1\le e^{2\cL^\beta}$.
Separate $\eta_Y(b)e(-\omega b/Y)$ by Mellin inversion in $b/Y$.
As above, the transform has polylogarithmic $L^1$ norm and arbitrarily strong
logarithmic tail past $|\tau|=\cL^{A_0+5}$. For the tail one may take absolute
values in the congruence energy, retaining $b\asymp_k Y$ on these tuples.
For each fixed $\tau$ the prime sum factors across the disjoint bands.
Bound the factors $i\ge2$ trivially by $O_k(Y/P_1)$, retaining the normalized first factor
\[
  P_\psi(\chi, t) := \frac{1}{P_1} \sum_{p \in \cP_{j_1, r_1}} (\psi\chi)(p)\,p^{i(t - \tau)} \qquad (|\tau| \le \cL^{A_0+5}).
\]
Cauchy--Schwarz in the Mellin integral and in the sums over $\psi$ and the tuples
costs a fixed power of $\cL$ (depending on $k,A_0$). It suffices to bound
\eqref{T:eq:char-energy-goal} with $A_Y$ replaced by $Y P_\psi$, uniformly in
the tuple and frequency $\tau$. Define
\[
  \cX_{\rm large}(g, t, \psi) := \bigl\{ \chi \pmod{Q_g} : |P_\psi(\chi, t)| > \cL^{-A_s} \bigr\}.
\]

\begin{lemma}[Sparse character set and small-value bound] \label[lemma]{T:lem:char-sparse}
For every fixed dyadic tuple $\mathbf P$ and character $\psi\bmod q$, the following estimates are unconditional. In (i) take any $g\mid qH$ with $g\le N_0^{1/2}$.
\begin{enumerate}[label=(\roman*)]
  \item $|\cX_{\rm large}(g, t, \psi)| \le \exp\bigl(O(\cL^{1-\alpha}\log \cL)\bigr) = H^{o(1)}$.
\item After this replacement, the total over all $g$ and the corresponding small-value characters is $O_k(Y^2 X\cL^{-2A_s+2C+3})$, before the previously described summation costs.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Put $\ell := \lfloor \log(4 Q_g) / \log(2P_1) \rfloor$. Since $\psi(p)$ is fixed, $P_\psi(\chi, t)^\ell$ is a Dirichlet polynomial in $\chi \pmod{Q_g}$ of length $(2P_1)^\ell \le 4 Q_g$ with squared $\ell^2$-coefficient norm at most $\ell! (2/P_1)^\ell$ by unique factorization. By exact orthogonality of Dirichlet characters modulo $Q_g$,
\[
  |\cX_{\rm large}(g, t, \psi)|\,\cL^{-2\ell A_s}
  \le \sum_{\chi \pmod{Q_g}} |P_\psi(\chi, t)|^{2\ell}
  \le 4\varphi(Q_g)\,\ell!\left(\frac{2}{P_1}\right)^\ell
\ll P_1\,\ell!\,4^\ell ,
\]
since $Q_g/P_1^\ell\le 2^{\ell+1}P_1$. Taking logarithms and restoring the
threshold factor $\cL^{2\ell A_s}$ gives
$\log(2+|\cX_{\rm large}|)\ll_{A_s}\ell(\log(2\ell)+\log\cL)+\log P_1
\ll_{A_s}\cL^{1-\alpha}\log\cL$.

(ii) On $\chi \notin \cX_{\rm large}(g, t, \psi)$, $|P_\psi(\chi, t)|^2 \le \cL^{-2A_s}$. Summing the remaining factor over all $\chi \pmod{Q_g}$ and all $g \mid qH$ via Parseval modulo $qH$ gives
\begin{align*}
  \sum_{g \mid qH} \frac{1}{\varphi(Q_g)} \sum_{\chi \pmod{Q_g}} |M_\mu(\chi, t) N_{\beta, g}(\chi, t)|^2
  &= \sum_{r' \pmod{qH}} \left| \sum_{mn \equiv r' \pmod{qH}} \alpha_m \beta_n (mn)^{it} \right|^2 \\
  &\ll X \cL^{2C+3},
\end{align*}
because $mn < H \le qH$ implies each residue class modulo $qH$ contains at most one product $mn$.
\end{proof}

\begin{proposition}[Character-aspect Gram-matrix duality] \label[proposition]{T:prop:gram-duality}
Let $g \mid qH$ with $g \le N_0^{1/2}$, so $N_1 = N_0 / g \ge H^{\delta/2}$. Suppose there exists $\eta_1 > 0$ such that every non-principal character $\xi \pmod{Q_g}$ satisfies
\begin{equation} \label{T:eq:char-sum-hyp}
  \left|\sum_{n' \sim N_1} \xi(n')\right| \ll N_1 H^{-\eta_1}.
\end{equation}
Then for every $\psi \pmod q$,
\begin{equation} \label{T:eq:gram-duality-bd}
  \sum_{\chi \in \cX_{\rm large}(g, t, \psi)} |N_{\beta, g}(\chi, t)|^2 \ll \left(\frac{N_0}{g}\right)^2 \cL^{2C}.
\end{equation}
\end{proposition}
\begin{proof}
Consider the Hermitian Gram matrix $\Gamma_{\chi_1, \chi_2} := \sum_{n' \sim N_1} (\chi_1 \overline{\chi_2})(n')$ indexed by $\chi_1, \chi_2 \in \cX_{\rm large}(g, t, \psi)$. Its diagonal entries satisfy $\Gamma_{\chi_1,\chi_1}\le N_1+1$. For $\chi_1 \neq \chi_2$, $\xi = \chi_1 \overline{\chi_2}$ is non-principal modulo $Q_g$, so \eqref{T:eq:char-sum-hyp} and Lemma~\ref{T:lem:char-sparse}(i) yield the row-sum bound
\[
  \sum_{\chi_2 \in \cX_{\rm large}} |\Gamma_{\chi_1, \chi_2}|
  \le N_1+1 + |\cX_{\rm large}|\,O(N_1 H^{-\eta_1})
  \ll N_1.
\]
By Hermitian duality, $\sum_{\chi \in \cX_{\rm large}} |\sum_{n' \sim N_1} a_{n'} \chi(n')|^2 \ll N_1 \sum_{n' \sim N_1} |a_{n'}|^2$. Taking $a_{n'} = \beta_{gn'}(gn')^{it}$ gives \eqref{T:eq:gram-duality-bd}.
\end{proof}

Let $F$ be fixed, large enough that $|t|+|v|+|\tau|\le\cL^F$ throughout
these integrations. Along with \eqref{T:eq:char-sum-hyp} use the bound
\begin{equation}\label{T:eq:rough-mu-hyp}
 \sup_{\chi\bmod Q_g}\sup_{|t-v|\le\cL^F}|M_\mu(\chi,t)|
          \ll_{F,A'}M\cL^{-A'}.
\end{equation}

Substituting \eqref{T:eq:gram-duality-bd} and \eqref{T:eq:rough-mu-hyp} into the $\cX_{\rm large}$ portion of \eqref{T:eq:char-energy-goal} gives
\begin{align*}
  \sum_{\substack{g \mid qH \\ g \le N_0^{1/2}}} \frac{1}{\varphi(Q_g)} \sum_{\chi \in \cX_{\rm large}(g, t, \psi)} |P_\psi|^2 |M_\mu|^2 |N_{\beta,g}|^2
  &\ll M^2 \cL^{-2A'} \sum_{g \mid qH} \frac{g \log\log H}{qH} \cdot \frac{N_0^2}{g^2} \cL^{2C} \\
  &\ll X\,\cL^{2C - 2A' + 2} \sum_{g \mid qH} \frac{1}{g}
  \ll X\,\cL^{2C - 2A' + 3}.
\end{align*}
Multiplying by $Y^2 \varphi(q)^2 \cL^{O(A_0) + 2k\beta}$ and choosing $A_s$ and $A'$ sufficiently large in terms of $A, C, A_0, k$ establishes \eqref{T:eq:maj-goal}.

\subsubsection{Verification of the two hypotheses}

Using the elementary identity
\begin{equation} \label{T:eq:rough-mu-identity}
  \mu(m) R_z(m) = \sum_{\substack{a \mid m \\ P^+(a) \le z}} \mu(m/a),
\end{equation}
extend $\chi$ modulo $Q_g$ to the induced character $\chi'$ modulo $qH$.
On $z$-rough $m$, $\chi'(m)=\chi(m)\ind_{(m,H)=1}$, since $z>q$.
After convolution, use the character $\chi'$ on both factors.
For $a>\sqrt M$, Rankin's trick bounds the absolute contribution by
\[
  2M \sum_{\substack{a>\sqrt M\\ P^+(a)\le z}}a^{-1}
  \ll M\exp(-c\cL^{1-\zeta})(\log z)^{O(1)} ,
\]
using exponent $1/\log z$ and the Euler product on $p\le z$. For the other
$a$, the inner interval has endpoints $M/a$ and $(1+\kappa)M/a$ in
$[H^{\delta/2},2H]$, and $\sum_{P^+(a)\le z}a^{-1}\ll\log z\le\cL$.
It thus suffices to show, for characters $\xi$ modulo any divisor of $qH$
(including $qH$ itself),
\begin{equation}\label{T:eq:plain-mu-hyp}
 \sup_{|w|\le\cL^F}\left|\sum_{n\le U}\mu(n)\xi(n)n^{iw}\right|
 \ll_{F,A'} U\cL^{-A'-2}\qquad(H^{\delta/2}\le U\le2H).
\end{equation}

\begin{proof}[Verification under \cref{T:hyp:qrh}]
Write $\sigma_0=1-\theta_0/2$. For a primitive nonprincipal character,
the Borel--Carath\'eodory and three-circles argument in
\cite[proof of Lemma~B.1]{KC1} bounds $|\log L(s,\chi^*)|$ by
$O_{\theta_0}((\log(q^*(|t|+3)))^\nu)$ for some $\nu<1$.
It applies also to $\zeta$ away from its pole, using compactness for bounded heights
on the line $\sigma_0$. Hence
$|L(s,\chi^*)|^{\pm1}\ll_{\theta_0,\eta}(q^*(|t|+2))^\eta$
on $\sigma=\sigma_0$ for every $\eta>0$, where $q^*$ is the conductor.
The same bounds hold for $\sigma_0\le\sigma\le 1+1/\log U$
away from the pole of the principal character; its reciprocal is regular there.
For any modulus dividing $qH$, writing the product below over its primes
(or bounding by all primes of $qH$), the missing Euler factors satisfy

\begin{equation} \label{T:eq:imprim-euler-qrh}
\prod_{\substack{p \mid qH \\ p \nmid q^*}} \bigl|1 - \chi^*(p) p^{-(1 - \theta_0/2 + it)}\bigr|^{\pm 1}
  \le \prod_{p \le 3\cL} \bigl(1 - p^{-(1 - \theta_0/2)}\bigr)^{-1}
  \le \exp\!\left(O_{\theta_0}\!\left(\frac{\cL^{\theta_0/2}}{\log \cL}\right)\right)
  = H^{o(1)}
\end{equation}
because the number of distinct prime factors of $qH$ is at most
$(1+o(1))\cL/\log\cL$; replacing them by the smallest such primes increases
the upper bound. In particular, along the contours below the relevant Dirichlet
series are $O_{\eta,\theta_0}(H^{3\eta})$ after decreasing $\eta$ if necessary.

Use the truncated Perron formula with $T=H^{\delta\theta_0/8}$ and
$\eta=\delta\theta_0/256$, moving the line to $\sigma_0$.
For the nonprincipal sum use $L(s,\xi)$; for the twisted M\"obius sum use
$1/L(s-iw,\xi)$, whose possible principal-character pole in the denominator
causes no singularity. For an initial sum to $U$ choose the Perron endpoint
$\lfloor U\rfloor+1/2$. Since the coefficients are bounded by one and
$T\ll U$, the truncation error is $O(U\cL^2/T)$, by summing the usual
$\min(1,(T|\log(U/n)|)^{-1})$ weight. The vertical and horizontal segments
are, respectively,
\[
 O(U^{\sigma_0}H^{3\eta}\log T),\qquad O(UH^{3\eta}/T).
\]
For $U\ge H^{\delta/2}$ all three terms are $O(UH^{-\delta\theta_0/16})$.
This proves \eqref{T:eq:plain-mu-hyp} and, by taking differences of
initial sums, \eqref{T:eq:char-sum-hyp}. The two estimates establish
\eqref{T:eq:maj-goal}.

\end{proof}

\subsection{Minor arcs and the determinant lattices}\label{T:sec:lattice}

The minor-arc estimate needed by the reduction is
\begin{equation}\label{T:eq:min-goal}
  |\widetilde Q_Y^{\rm min}|\ll_A XY\cL^{-A}.
\end{equation}
We describe the lattice identities for this estimate, then specify where the
formal argument obtains cancellation. The size of an index-$H$ lattice alone
does not imply \eqref{T:eq:min-goal}.

As in \cite[Section~9]{Lichtman2026}, let $d\in[D,2D)$ be a squarefree product
of auxiliary primes from the active bands, coprime to $abns$ and to $H$. Write
\begin{equation}\label{T:eq:lifted-H}
 \sv=(bdm,s)^{\mathsf T},\qquad \sv'=(adr,n)^{\mathsf T},\qquad
 t=d^{-1}\det(\sv,\sv')=bmn-ars .
\end{equation}
On the exact cofactor relation $t=H(b-a)$. On either Fourier kernel we have
$H\mid t$ and $|t/H|\le C_\psi Y$ on its support. Restrict to $(a,b)=1$ and to
the endpoints $(b,s)=(a,n)=1$ after the exceptional terms of
\cref{T:sec:ramare}. On a coprime pair with a forbidden endpoint the
exact determinant indicator vanishes, so the minor kernel is the negative of
the major kernel there. The absolute major-arc estimate bounds the cost of this restriction. Then $t=0$ is impossible: otherwise $b\mid ars$ would
give $b\mid s$, since $(a,b)=1$, $r$ is $z$-rough, and all the primes of $b>1$
are below $z$. If a prime $p$ divides both $bdm$ and $s$, it divides $m$ and
thus satisfies $p>z$ and $p\nmid H$. It also divides $t$, so $p\mid t/H$,
which is impossible for large $H$ since $0<|t/H|\le C_\psi Y<z$.
The same argument with the endpoints exchanged proves $(adr,n)=1$.
Both first coordinates are units modulo $H$.

\begin{definition}[Determinant lattices]\label[definition]{T:def:lambda-alpha}
For $0\le\alpha<H$ put
\begin{equation}\label{T:eq:lambda-alpha}
 \Lambda_\alpha=\{(x,y)\in\Z^2:y\equiv\alpha x\pmod H\}
   = \begin{pmatrix}1&0\\\alpha&H\end{pmatrix}\Z^2.
\end{equation}
The primitive vectors $\Lambda_\alpha^*$ are the $(x,\alpha x+Hz)$ with
$(x,z)=1$. Here $z$ is an integer coordinate local to this definition.
\end{definition}
If $(x,H)=1$ the vector belongs to the unique lattice with
$\alpha\equiv yx^{-1}\pmod H$. If also $(x,y)=1$ it is lattice-primitive.
For $\sv$ in this lattice with $(x,H)=1$, the equivalence
$H\mid\det(\sv,\sv')\Longleftrightarrow\sv'\in\Lambda_\alpha$ follows
on reducing modulo $H$. Thus a transition on the support in question stays
in the same lattice.

Fix $\sv_0=(u,v)^{\mathsf T}\in\Lambda_\alpha^*$ with $u\ge2$, and put
$z_0=(v-\alpha u)/H$. Choose $0\le c<u$ with $cz_0\equiv1\pmod u$.
Let $r_0=c/u$ and $b_0=\alpha c+H(cz_0-1)/u$. Then
\begin{equation}\label{T:eq:G-tilde-H}
 G=\begin{pmatrix}u&c\\v&b_0\end{pmatrix}
  =\begin{pmatrix}u&u r_0\\ v& v r_0-H/u\end{pmatrix}
  =\begin{pmatrix}1&0\\\alpha&H\end{pmatrix}
    \begin{pmatrix}u&c\\z_0&(cz_0-1)/u\end{pmatrix}.
\end{equation}

\begin{lemma}[Relative coordinates]\label[lemma]{T:lem:G-tilde-exact}
The columns of $G$ form a basis of $\Lambda_\alpha$ of determinant $-H$.
Write $\tau(w)=w_1+r_0w_2$. For integer column vectors $w,w'$ one has
\begin{equation}\label{T:eq:exact-rel-det}
 \det(Gw,Gw')=-H\det(w,w'),\qquad
 Gw=(u\tau(w),v\tau(w)-Hw_2/u)^{\mathsf T}.
\end{equation}
For primitive $w$ with first coordinate of $Gw$ at least $2$, choose
$\widehat w$ with $\det(w,\widehat w)=1$. The reduced completion parameter of
$Gw$ in this lattice satisfies
\begin{equation}\label{T:eq:transported-r}
 r_{Gw}\equiv\tau(\widehat w)/\tau(w)\pmod1 .
\end{equation}
For $p\nmid H$, the condition $p\mid (Gw)_1$ is the line
$u w_1+c w_2\equiv0\pmod p$.
\end{lemma}
\begin{proof}
The rightmost factor in \eqref{T:eq:G-tilde-H} has determinant $-1$.
This proves the basis statement and \eqref{T:eq:exact-rel-det}.
The vector $G\widehat w$ completes $Gw$ with determinant $-H$.
Any other completion with this determinant differs by an integer multiple
of $Gw$, giving \eqref{T:eq:transported-r}. The first row of $G$ is nonzero
modulo $p$, since $G$ is invertible modulo $p$.
\end{proof}

In relative coordinates the argument $t/H$ of the Fourier kernel is
$-\det(w,w')/d$. The physical box and the distribution of the base point
still depend on $H$.

\begin{lemma}[Block size and interpolation]\label[lemma]{T:lem:block-interp-H}
Let $P=DYM$, $Q=N_0$, $\mathcal B=[P,16P]\times[Q,2Q]$,
and $MN_0\le 3H$, with $DY\ge1$. Then
\begin{equation}\label{T:eq:fiber-size-bd}
 \max_\alpha |\Lambda_\alpha^*\cap\mathcal B|\ll DY.
\end{equation}
Let $\sA=\bigoplus_\alpha\sA_\alpha$ be a self-adjoint operator on a finite
orthogonal sum. Suppose $f=\sum_{\alpha,v} f_{\alpha,v}u_{\alpha,v}$, where
$v$ ranges over these lattice points and $u_{\alpha,v}$ belongs to block
$\alpha$. Set $F=\max_{\alpha,v}|f_{\alpha,v}|$ and
$\mathcal T_R=\sum_{\alpha,v}\|\sA_\alpha^R u_{\alpha,v}\|^2$. For every
integer $R\ge1$,
\begin{equation}\label{T:eq:interp-H}
 |\langle f,\sA f\rangle|\ll
   \|f\|^{2-1/R}(DY F^2\mathcal T_R)^{1/(2R)} .
\end{equation}
\end{lemma}
\begin{proof}
In each nonempty block choose $\sv_0\in\Lambda_\alpha^*\cap\mathcal B$.
Write every $\sv'=Gw$ in its basis. The determinant bound gives
$|w_2|=|\det(\sv_0,\sv')|/H\le32PQ/H\le96DY$.
For fixed $w_2$, $1/16\le w_1+r_0w_2\le16$ leaves at most $16$ choices for
$w_1$. This proves \eqref{T:eq:fiber-size-bd}. Blockwise Cauchy--Schwarz gives
$\|\sA^Rf\|^2\ll DY F^2\mathcal T_R$. Apply H\"older's inequality to the
spectral measure of $f$ with the powers $1$ and $2R$ to obtain
\eqref{T:eq:interp-H}.
\end{proof}

\subsection{Base points and their arithmetic weights}\label{T:sec:equidist}

The position density can be obtained uniformly in $H$ by elementary counting.
A point in two different fibers is counted once in each fiber in this result,
as required when summing over lattice bases.

\begin{proposition}[Position density of lattice-primitive points]\label[proposition]{T:prop:equidist-H}
Fix $\delta>0$. Suppose $H^\delta\le P,Q\le H^2$, and let
$I_1\subseteq[1,16]$ and $I_2\subseteq[1,2]$ be intervals. Then
\begin{equation}\label{T:eq:equidist-H}
 \frac1{PQ}\sum_{\alpha\bmod H}
   \#\{(u,v)\in\Lambda_\alpha^*:u/P\in I_1,\ v/Q\in I_2\}
   =\frac{|I_1||I_2|}{\zeta(2)}+O_\delta(H^{-\delta/10}).
\end{equation}
\end{proposition}
\begin{proof}
Fix the representatives $0\le\alpha<H$; primitivity means
$(u,(v-\alpha u)/H)=1$. Detect this by M\"obius inversion:
if $e$ divides both entries of the gcd, write $u=eu'$ and $v=ev'$.
Then $v'\equiv\alpha u'\pmod H$. There are $g=(u',H)$ possible
$\alpha$ if $g\mid v'$, and none otherwise. Writing $u'=gm$ and $v'=gn$,
the count before division by $PQ$ is exactly
\begin{equation}\label{T:eq:case2-mobius}
 \sum_{e\ge1}\mu(e)\sum_{g\mid H}g
 \sum_{\substack{egm\in PI_1\\(m,H/g)=1}}1
 \sum_{egn\in QI_2}1 .
\end{equation}
Let $V=\min(P,Q)$ and $K=V^{1/6}$. Since $m,n$ are positive, the two counts
are bounded by $16P/(eg)$ and $2Q/(eg)$. Thus the terms with $e>K$ or
$g>K$ contribute $O(PQ\,\tau(H)/K)$ in absolute value.
For $e,g\le K$ the counts are, uniformly in the endpoints,
\[
 \frac{P|I_1|}{eg}\,\frac{\varphi(H/g)}{H/g}+O(\tau(H)),
 \qquad \frac{Q|I_2|}{eg}+O(1).
\]
After multiplication by $g$ and summation, the errors are
$O((P+Q)\tau(H)^2\log(2K)+K^2\tau(H)^2)$. Extending the main
term to all $e,g$ costs $O(PQ\,\tau(H)/K)$. Its factor is
\[
 \sum_{e\ge1}\frac{\mu(e)}{e^2}
 \sum_{g\mid H}\frac1g\frac{\varphi(H/g)}{H/g}
 =\frac1{\zeta(2)H}\sum_{d\mid H}\varphi(d)=\frac1{\zeta(2)}.
\]
Use $\tau(H)=H^{o(1)}$ and $V\ge H^\delta$ to get the stated error.
\end{proof}

The moment requires finer information: the completion parameter $r_0=c/u$
is restricted to an interval and the line defined by $(u,c)$ is prescribed
at each prime of a squarefree modulus. For example, on fixing $u$ and
$c$ coprime to $u$, the exact congruence governing $v$ is
\begin{equation}\label{T:eq:y-ap}
 v=H\bar c+ut,\qquad t\in\Z,\quad \bar c\equiv c^{-1}\pmod u .
\end{equation}
Indeed $(v-\alpha u)/H\equiv\bar c\pmod u$ and the different
$\alpha$ correspond to the residue of $t$ modulo $H$.
The box count \eqref{T:eq:equidist-H} integrates over $c/u$ and imposes no
line conditions. Neither that count nor a fixed-shift equidistribution
formula supplies the required joint estimate for arbitrary reflected
coefficients. The box product here is $PQ=DYX$; $X/H$ can approach zero.

\subsection{The minor-arc estimate in the formal proof}\label{T:sec:minor-closure}

The formal proof of \cref{prop:typical} uses a gcd decomposition before
introducing its box sums. For an integer $n$ in the original correlation put
$g=(n,H)$, $h=H/g$, and $n'=n/g$. Then $(n',h)=1$ and
$H-n=g(h-n')$. The primes of the active bands are coprime to $H$, so
multiplying by $g$ preserves their divisibility tests. For Liouville the
two factors $\lambda(g)$ multiply to $1$. For M\"obius the summand vanishes
unless $g$ is squarefree and both $n'$ and $h-n'$ are coprime to $g$;
on the remaining terms $\mu(g)^2=1$.

In \texttt{ChowlaMinor.minor\_arc\_chowla\_bound} of \cite{Repo}, the
significant divisors satisfy
$h\mid H$ and $h\ge H\exp(-\cL^{3/5})$. In a retained box, $M,N\ge h^{1/50}$ and
$h/\cL^{A_{\rm pos}+5}\le MN\le2h$.
The first coefficient is bounded, supported on integers coprime to $h$,
and has all prime factors above
$\lfloor\exp(\cL^{1/2-\varepsilon/16})\rfloor$. The second coefficient is
bounded by $\cL^{C_\beta}$ and is also supported on integers coprime to $h$.
With the prime-pool and separation conditions of that declaration and
$Y=2^j$, its conclusion is
\[
   |\text{\rm minorSum}(P_{\rm pool},h,M,N,\alpha,\beta,j,A_0,\cL)|
     \le MN Y\cL^{-A_{\rm pos}} .
\]
Here $P_{\rm pool}$ denotes the list of prime pools, distinct from the box
length $P$. In the formal assembly the divisibility split supplies the
coprimality conditions and the remaining boxes and divisors are estimated
separately. The theorem for these coefficients has no zero-free premise.
Using it for an arbitrary coefficient supported also on $(n,h)>1$ would
change its hypotheses. The stronger unrestricted estimate
\eqref{T:eq:min-goal} used in the alternative reduction is left as an
explicit input there.

The two parity-free declarations \texttt{ChowlaTop.\allowbreak kc\_typical\_all}
and \texttt{ChowlaLiouvilleTop.\allowbreak kcl\_\allowbreak typical\_\allowbreak all\_allN}
supply precisely the two typical sums in \cref{prop:typical}, for
$\mu$ and $\lambda$ respectively, by taking the Boolean flag first false,
then true. These are the inputs to the all-target assembly in the body
of this paper. Their proofs invoke the Dirichlet GRH development for the
analytic steps described in \cref{sec:typ}.

\subsection{The Liouville weight}

For completeness, the rough first coefficient admits a direct comparison.
For $m\ge1$ and $R_z(m)=\ind_{P^-(m)>z}$ (with $P^-(1)=\infty$),
\[
 \lambda(m)R_z(m)=
  \sum_{d^2\mid m} R_z(d)\,\mu(m/d^2)R_z(m/d^2).
\]
This follows prime by prime from $\lambda=\mathbf{1}_{\rm squares}*\mu$.
Each $d>1$ contributing to the difference from $\mu(m)R_z(m)$ exceeds
$z$. For weights $|w_m|\le1$ and any subset of $(M,2M]$, the absolute
difference of the two weighted sums is at most
$\sum_{d>z}\lfloor2M/d^2\rfloor\ll M/z$.
Also the Dirichlet inverse of $\lambda R_z$ is $\mu^2 R_z$, by the Euler
factors, and $\lambda(aq)=(-1)^k\lambda(q)$ if $a$ is a product of $k$
active primes. The complete Liouville estimate, including its Type~I
progressions and the other reflected factor, is furnished by the Liouville
declaration above.

\fi

\section{The doubling reduction}\label[appendix]{app:odd}

Fix $0<\varepsilon<1$ in the definition of the bands for both $H$ and $2H$.
We give the transfer used in \cref{sec:odd} to apply the even-target exceptional
estimate to odd $H$. The comparison is valid for this entire range of
$\varepsilon$.

\begin{lemma}\label[lemma]{lem:scale}
For $H\ge4$ we have $s(H)\le s(2H)\le 2s(H)$ and $B(2H)\le B(H)+1$.
\end{lemma}

\begin{proof}
Since $\log H\le\log 2H\le 2\log H$ and $0<\varepsilon/8<1$, we get
$s(H)\le s(2H)\le 2^{\varepsilon/8}s(H)\le2s(H)$. Moreover
$\log\log 2H\le\log 2+\log\log H$, so the quantity inside the floor in the definition of $B$
increases by at most $\tfrac12-\tfrac\varepsilon4<1$ when $H$ is replaced by $2H$.
\end{proof}

\begin{lemma}\label[lemma]{lem:hits}
Let $H\ge4$, $n\ge1$ and $0\le j<B(2H)$. If $j$ is a hit for $2n$ with respect to $2H$, then
there is a prime $p$ with $p\nmid H$, $p\mid n$ and $p\in I_j(H)\cup I_{j+1}(H)$.
Consequently
\[
  |J_{2H}(2n)|\le 2\,|J_H(n)|+2 .
\]
\end{lemma}

\begin{proof}
Let $p\in I_j(2H)$ be a prime with $p\nmid 2H$ and $p\mid 2n$. Then $p$ is odd, so $p\nmid H$ and
$p\mid n$. By \cref{lem:scale},
\[
  \exp(2^{j}s(H))\le\exp(2^{j}s(2H))<p\le\exp(2^{j+1}s(2H))\le\exp(2^{j+2}s(H)),
\]
so $p\in I_j(H)\cup I_{j+1}(H)$. This proves the first claim. If moreover $j+1<B(H)$, it
follows that $j\in J_H(n)$ or $j+1\in J_H(n)$. Since $j<B(2H)\le B(H)+1$, the only other
possibilities lie in $E_H=\{j\in\mathbb Z_{\ge0}:B(H)-1\le j\le B(H)\}$.
Consequently
\[
  J_{2H}(2n)\subseteq J_H(n)\cup\{\,i-1:\ i\in J_H(n),\ i\ge1\,\}\cup E_H .
\]
The second set has at most $|J_H(n)|$ elements, and $|E_H|\le2$ also when
$B(H)=0$. This gives the stated bound.
\end{proof}

\begin{lemma}[Doubling]\label[lemma]{lem:doubling}
For $H\ge4$ and $k\ge1$, the map $n\mapsto2n$ is an injection of $\Exc_k(H)$ into
$\Exc_{2k+2}(2H)$. In particular $|\Exc_k(H)|\le|\Exc_{2k+2}(2H)|$.
\end{lemma}

\begin{proof}
If $2n$ is $(2k+2)$-typical with respect to $2H$, then $|J_{2H}(2n)|\ge 6k+6$, and
\cref{lem:hits} gives $|J_H(n)|\ge 3k+2\ge 3k$, so $n$ is $k$-typical with respect to $H$.
Applying the contrapositive to $n$ and to $H-n$, and noting $2H-2n=2(H-n)$, we see that
$n\in\Exc_k(H)$ implies $2n\in\Exc_{2k+2}(2H)$. Indeed $0<n<H$ gives
$0<2n<2H$, and multiplication by $2$ on the integers is injective.
\end{proof}

By \cref{lem:doubling} and the even case of \cref{prop:exceptional}, applied to $2H$ with
$2k+2$ in place of $k$, we get
$|\Exc_k(H)|\le C\cdot2H/(\log 2H)^{1-\varepsilon}\le2CH/L^{1-\varepsilon}$ for every large $H$.
The injection is used only for counting; no relation between the sums $S_f(H)$ and $S_f(2H)$
is claimed or needed.


\Needspace{17\baselineskip}
\section{Formal statements and modules}\label[appendix]{app:lean}

The quantitative theorem \texttt{KcOmegaTargetMobiusPair} of \cref{sec:results} reads as
follows; its antecedent is not used in the proof (\cref{sec:pitfalls}).
\par\noindent\begin{minipage}{\linewidth}
\begin{lstlisting}
(∃ β₀ : ℝ, β₀ < 1 ∧ ∀ (d : ℕ) [NeZero d] (χ : DirichletCharacter ℂ d) (s : ℂ),
    0 < s.re → s.re < 1 → DirichletCharacter.LFunction χ s = 0 → s.re ≤ β₀) →
∀ ε : ℝ, 0 < ε → ∃ C : ℝ, 0 < C ∧ ∀ N : ℕ, 3 ≤ N →
  |∑ n ∈ Finset.range N, (ArithmeticFunction.moebius n : ℤ)
      * (ArithmeticFunction.moebius (N - n) : ℤ)|
    ≤ C * (N:ℝ) / (Real.log (N:ℝ))^(1 - ε) ∧
  |∑ n ∈ Finset.range N, (ArithmeticFunction.liouville n : ℤ)
      * (ArithmeticFunction.liouville (N - n) : ℤ)|
    ≤ C * (N:ℝ) / (Real.log (N:ℝ))^(1 - ε)
\end{lstlisting}
\end{minipage}\par

\Cref{tab:modules} lists selected platform modules, with the contributor handles
recorded by the project. The last row and its helpers belong to the upstream
quantitative development \cite{UpstreamPair}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}llrl@{}}
Module (\texttt{Conjectures.Goldbach.*}) & Content & Lines & Contributor\\\hline
\texttt{MoebiusGoldbachComplement} & auxiliary estimates under GRH & 17627 & \texttt{wlwlw}\\
\texttt{ChowlaReflectedExceptionalPairs} & exceptional pairs, even $H$ & 2391 & \texttt{l1ssandra}\\
\texttt{BinaryChowlaMoebius} & $\mu$, even $H$, with rate & 18569 & \texttt{xilin3}\\
\texttt{ChowlaTypicalLiouvilleCancellation} & typical pairs for $\lam$ & 20375 & \texttt{xilin3}\\
\texttt{BinaryChowlaLiouville} & $\lam$, even $H$, with rate & 218 & \texttt{socralee}\\
\texttt{KcRadicalChowlaMoebius} & $\mu$, small radical; doubling & 1549 & \texttt{furdust02}\\
\texttt{KcRadicalChowlaLiouville} & $\lam$, small radical & 1611 & \texttt{socralee}\\
\texttt{KcTargetThm15TwoLiouville} & $\lam$, all $N$ & 1606 & \texttt{socralee}\\
\texttt{KcTargetThm15TwoMoebius} & $\mu$, all $N$ & 194 & \texttt{saundersashley201}\\
\texttt{KcOmegaTargetMobiusPair} & $\mu$ and $\lam$, all $N\ge3$, with rate & 454+6358 & \texttt{orangentle}\\
\end{tabular}
\caption{Lean modules and contributors. Line counts refer to the corresponding source revisions. The second number
in the final row counts its helper files.}
\label{tab:modules}
\end{table}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}